\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Rapid mixing of path-integral Monte Carlo for the two-dimensional transverse-field Ising model throughout the disordered phase and in every nonzero longitudinal field},pdfauthor={Yan Ru Pei},pdfkeywords={transverse-field Ising model, path-integral Monte Carlo, worldline dynamics, mixing time, spatial mixing, longitudinal field, random-cluster representation, quantum Monte Carlo}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\TV}[1]{\|#1\|_{\mathrm{TV}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\din}{\partial^{\mathrm{in}}}
\newcommand{\dout}{\partial^{+}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Rapid mixing of path-integral Monte Carlo\\for the two-dimensional transverse-field Ising model\\throughout the disordered phase and in every nonzero longitudinal field}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{Version 2, December 8, 2026\\[2pt]\small Version 1: November 20, 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the ferromagnetic transverse-field Ising model on the square lattice at positive temperature, with longitudinal field \(\lambda\), together with the worldline heat-bath chain of path-integral Monte Carlo, which resamples the imaginary-time path of one spin at a time from its conditional law. We prove that this chain mixes in \(O(n\log(n/\varepsilon))\) steps on \(L\times L\) squares with arbitrary boundary worldlines and on \(L\times L\) tori, where \(n=L^2\), in two regimes: at zero longitudinal field throughout the disordered phase \(J/h<\rho_c(\beta h)\), where \(\rho_c\) is the critical coupling of the associated space--time Ising model, and at every nonzero longitudinal field, for all values of the inverse temperature \(\beta\), the coupling \(J\) and the transverse field \(h\). Previous rigorous mixing bounds for worldline chains on the two-dimensional model required high temperature or a strong transverse field. The proof carries the two-dimensional route from weak mixing to rapid mixing of Martinelli, Olivieri and Schonmann over to the Polish space of worldlines, using the monotonicity and censoring inequalities of Martinelli and Wouts. Each use of the finiteness of the spin space is replaced by bounded density ratios, by the atoms of the a priori measure at the constant paths, or by Lindvall's monotone maximal coupling, which we choose measurably in the local fields. The equilibrium input is exponential decay, in finite boxes, of the influence of the boundary condition on the central spin. At zero field we derive it from the decay of correlations of Bj\"ornberg and Grimmett with Lieb's inequality. In a nonzero field we prove it for all parameters, following Ott's strategy for the classical Ising model in a field: a random-current bound of Crawford and Ioffe, which we transfer to boxes with a site-dependent field, a space--time random-cluster representation with a field, whose spatial Markov property we derive from the Mecke equation, and a two-scale estimate showing that the boundary cluster of the minus boundary condition does not reach the centre of the box. As by-products we obtain weak mixing in all finite volumes, a spectral gap bounded below uniformly on squares and tori, and strong mixing on squares with a volume prefactor.
\end{abstract}
\section{Introduction}\label{sec:intro}

Path-integral Monte Carlo samples the thermal state of a stoquastic quantum spin system by running a Markov chain on the classical configurations of its imaginary-time path integral. For the transverse-field Ising model these configurations are worldlines, one piecewise-constant path of signs for each spin. We prove that the standard single-worldline heat-bath chain mixes in \(O(n\log n)\) steps on the square lattice throughout the disordered phase at zero longitudinal field, and at every nonzero longitudinal field for all values of the other parameters, at every finite temperature.

\subsection{Model and chain}

Fix \(J,h>0\), \(\beta\in(0,\infty)\) and \(\lambda\in\R\). For a finite \(\Lambda\subset\Z^2\) or a torus \(\T_L=(\Z/L\Z)^2\), the transverse-field Ising Hamiltonian with longitudinal field \(\lambda\) is \(H=-J\sum_{\langle xy\rangle}Z_xZ_y-h\sum_xX_x-\lambda\sum_xZ_x\), with Pauli matrices \(X_x,Z_x\) and the sum over nearest-neighbour pairs. Its path-integral representation lives on the worldline space
\[
 \Sigma=\{\sigma\colon[0,\beta]\to\{-1,+1\}\ \text{c\`adl\`ag},\ \sigma(0)=\sigma(\beta)\}.
\]
Let \(\varphi\) be the law on \(\Sigma\) of the path that starts with a uniform sign and flips at the points of a Poisson process of intensity \(h\) on \([0,\beta]\), conditioned on an even number of flips. For \(\sigma,\tau\in\Sigma\) write \(\sigma\bullet\tau=\int_0^\beta\sigma(s)\tau(s)\dd s\), and write \(x\sim y\) for nearest neighbours. For finite \(\Lambda\subset\Z^2\) and boundary worldlines \(\tau\in\Sigma^{\Z^2\setminus\Lambda}\), the worldline measure is
\begin{equation}\label{eq:mu}
 \mu^\tau_\Lambda(\dd\sigma)=\frac1{Z^\tau_\Lambda}\exp\Bigl(J\sum_{\{x,y\}\subset\Lambda,\,x\sim y}\sigma_x\bullet\sigma_y+J\sum_{x\in\Lambda,\,z\notin\Lambda,\,x\sim z}\sigma_x\bullet\tau_z+\lambda\sum_{x\in\Lambda}\sigma_x\bullet\one\Bigr)\prod_{x\in\Lambda}\varphi(\dd\sigma_x),
\end{equation}
where \(\one\) is the constant path \(+1\). On a torus the boundary term is absent and we write \(\mu_{\T_L}\). On the torus, the law of \((\sigma_x(0))_x\) under \(\mu_{\T_L}\) is the distribution of a computational-basis measurement of the Gibbs state \(e^{-\beta H}/\operatorname{tr}e^{-\beta H}\) \cite[Proposition~2.2]{mw}; Lemma~\ref{lem:fk} below gives the corresponding identity for imaginary-time correlations at unequal times. The boundary worldlines \(\tau\) are arbitrary measurable paths; the constant paths \(\tau\equiv\pm\) give the usual plus and minus boundary conditions.

Let \(\Lambda\) be a square with boundary worldlines \(\tau\), or a torus, and \(n=|\Lambda|\). The \emph{worldline heat-bath chain} picks a site \(x\in\Lambda\) uniformly at random and replaces \(\sigma_x\) by a sample from the conditional law of \(\sigma_x\) given the other worldlines (and \(\tau\)). This conditional law is the law of a single spin in the time-dependent longitudinal field \(\lambda+J\sum_{z\sim x}\sigma_z(s)\), and it can be sampled exactly; Crosson and Slezak describe an implementation \cite[Appendix~A]{cs}. We write \(P\) for its transition kernel and \(t_{\mathrm{mix}}(\varepsilon)=\min\{k:\sup_\xi\TV{P^k(\xi,\cdot)-\mu^\tau_\Lambda}\le\varepsilon\}\). We also use the continuous-time chain in which every site is resampled at the rings of its own rate-one Poisson clock; its semigroup is \(P_t\).

\subsection{The disordered phase at zero longitudinal field}

In this subsection \(\lambda=0\). Bj\"ornberg and Grimmett \cite{bg} study the space--time Ising model on \(\Z^d\times S_b\), where \(S_b\) is a circle of length \(b\), with coupling \(\rho\) and transverse (death) rate \(1\), in the normalization of their space--time partition function \cite[(2.2)]{bg}. Let \(M^b_+(\rho)\) be its spontaneous magnetization and
\[
 \rho_c(b)=\inf\{\rho>0: M^b_+(\rho)>0\}\qquad\text{\cite[(6.2)]{bg}, with }d=2.
\]
Rescaling imaginary time by \(h\) maps the measures \eqref{eq:mu} with parameters \((J,h,\beta)\) to theirs with \((\rho,b)=(J/h,\beta h)\). So \(J/h<\rho_c(\beta h)\) says that the infinite-volume model at our parameters has no spontaneous magnetization, and for \(J/h>\rho_c(\beta h)\) the magnetization is positive. The infinite-volume equilibrium state is non-unique exactly when the spontaneous magnetization is positive \cite[p.~43]{bg}, so the disordered phase \(J/h<\rho_c(\beta h)\) is the uniqueness region with at most the critical curve \(J/h=\rho_c(\beta h)\) removed. Bj\"ornberg and Grimmett also prove that \(\rho_c\) equals the point \(\rho_s\) where the susceptibility diverges \cite[Theorem~6.6]{bg}; the input to that identification is proved in Bj\"ornberg's thesis \cite[Theorems~3.5.3--3.5.4]{bj}.

\begin{theorem}\label{thm:main}
Let \(\lambda=0\), and let \(J,h>0\) and \(\beta\in(0,\infty)\) satisfy \(J/h<\rho_c(\beta h)\). There are \(t_0,m>0\) depending only on \((\beta,J,h)\) with the following property. Let \(\Lambda\) be either a square \(\{1,\dots,L\}^2\) with arbitrary boundary worldlines \(\tau\in\Sigma^{\Z^2\setminus\Lambda}\), or the torus \(\T_L\), and let \(n=L^2\) and \(\mu=\mu^\tau_\Lambda\) (respectively \(\mu_{\T_L}\)). Then
\begin{align}
 \sup_{\xi}\TV{P_t(\xi,\cdot)-\mu}&\le 2n\,e^{-mt}\qquad (t\ge t_0),\label{eq:main-cont}\\
 \sup_{\xi}\TV{P^k(\xi,\cdot)-\mu}&\le\varepsilon\qquad\Bigl(k\ge 2n\bigl(t_0+m^{-1}\log(4n/\varepsilon)\bigr),\ 0<\varepsilon<1\Bigr).\label{eq:main-disc}
\end{align}
In particular \(t_{\mathrm{mix}}(\varepsilon)=O(n\log(n/\varepsilon))\), uniformly in \(L\) and in the boundary worldlines.
\end{theorem}

For the classical two-dimensional Ising model, Martinelli and Olivieri \cite{mo1} and Martinelli, Olivieri and Schonmann \cite{mos} obtained rapid convergence of Glauber dynamics arbitrarily close to the critical temperature by the route described below. Theorem~\ref{thm:main} is its counterpart for the path integral of the quantum model.

\subsection{Nonzero longitudinal field}

With a nonzero longitudinal field the conclusion holds for all values of the other parameters.

\begin{theorem}\label{thm:field}
Let \(\lambda\ne0\), \(J,h>0\) and \(\beta\in(0,\infty)\). Then the conclusions of Theorem~\ref{thm:main} hold, with \(t_0,m>0\) depending only on \((\beta,J,h,\lambda)\).
\end{theorem}

The only equilibrium input that depends on the regime is the following finite-volume decay, in which \(\mu^\pm_\Lambda\) denotes \eqref{eq:mu} with the constant boundary worldlines \(\tau\equiv\pm\).

\begin{theorem}[Finite-volume decay in a longitudinal field]\label{thm:decay}
Let \(\lambda\ne0\), \(J,h>0\) and \(\beta\in(0,\infty)\). There are \(C,\nu>0\), depending only on \((\beta,J,h,\lambda)\), such that for every \(N\ge1\) and \(s\in[0,\beta]\), with \(Q_N=[-N,N]^2\cap\Z^2\),
\[
 0\le\mu^+_{Q_N}(\sigma_0(s))-\mu^-_{Q_N}(\sigma_0(s))\le Ce^{-\nu N}.
\]
\end{theorem}

Theorem~\ref{thm:decay} is the space--time counterpart, in two dimensions, of Ott's exponential weak mixing for the classical Ising model in a nonzero field \cite[Theorem~6.1]{ott}, and we prove it in Section~\ref{sec:field} by his three-step strategy. Theorems~\ref{thm:main} and~\ref{thm:field} together cover every parameter point at positive temperature except the zero-field set \(\lambda=0\), \(J/h\ge\rho_c(\beta h)\). For \(J/h>\rho_c(\beta h)\) in this set the spontaneous magnetization is positive, and the decay in Theorem~\ref{thm:decay} fails at \(\lambda=0\).

\subsection{Context}

For worldline chains on the transverse-field Ising model, rigorous mixing bounds are known for one-dimensional systems, at high temperature, at strong transverse field, and on regular trees. Crosson and Harrow prove polynomial mixing of a single-site Metropolis chain for one-dimensional stoquastic Hamiltonians at inverse temperatures at most logarithmic in the number of qubits \cite{ch}. Crosson and Slezak prove \(O(n\log n)\) mixing of the worldline heat-bath chain on graphs of bounded degree by path coupling, under a high-temperature condition on \(\beta J\) that depends only on the maximal degree \cite[(2) and (13)]{cs}. Vuong gives a polynomial-time algorithm for the partition function, based on rapid mixing of a Glauber dynamics on time-discretized worldlines, under the spectral condition \(\Delta(J)\tanh(\beta h)/h\le1\), where \(\Delta(J)\) is the spectral width of the coupling matrix; for suitable coupling matrices beyond this condition, approximating the partition function is NP-hard \cite{vuong}. On the square lattice \(\Delta(J)=8J\), so the condition covers strong transverse fields \(h\ge 8J\) at every temperature and \(\beta J\le1/8\) at every field. In two dimensions these are explicit high-temperature or strong-field conditions; Theorem~\ref{thm:main} instead covers the whole disordered phase, and Theorem~\ref{thm:field} all temperatures in a nonzero longitudinal field.

Polynomial-time classical algorithms for the ferromagnetic model are known at every temperature. Bravyi simulates its thermal equilibrium properties through the approximation algorithm of Jerrum and Sinclair for the classical ferromagnetic Ising model \cite{bravyi}, and Bravyi and Gosset approximate the partition function of ferromagnetic transverse-field Ising and XY models on arbitrary graphs through perfect matchings and the Jerrum--Sinclair chain \cite{bgos}. These algorithms use different Markov chains and give no information on the worldline heat-bath chain. For a different quantum Monte Carlo scheme, Rayudu and Takahashi prove polynomial mixing of operator-loop updates for stoquastic XY models \cite{rt}. Martinelli and Wouts study Glauber dynamics on worldlines: they prove monotonicity, an FKG inequality and a censoring inequality for the path-integral measure, and sharp mixing bounds on regular trees \cite{mw}. They also note that a grand monotone coupling of the single-site laws is not known to exist \cite[Remark~4.5]{mw}, and that the logarithmic Sobolev constant of the worldline dynamics is infinite \cite[p.~2]{mw}. Rouz\'e and Stilck Fran\c{c}a construct quantum Gibbs samplers through a quantum Dobrushin--Shlosman condition and survey the known results for the two-dimensional model \cite[Section~6.2]{rf}. Their own two-dimensional result covers small transverse fields around the classical Ising model above its critical temperature, on tori.

\subsection{Strategy and what is new}\label{sec:strategy}

For lattice spin systems with a finite spin space in two dimensions, the route from equilibrium to dynamics is classical. Weak mixing in all finite volumes implies strong mixing on squares \cite{mos}. Strong mixing on squares implies a uniform spectral gap and, for attractive systems, exponential convergence of the continuous-time dynamics at a rate independent of the volume, through Holley's recursion \cite{holley,mo1}. Every one of these steps uses the finiteness of the spin space somewhere: in uniform lower bounds on the probability of single configurations, in couplings that minimize over finite sets, and in the identity \(\PP(\sigma_x\ne\sigma'_x)=|\E\sigma_x-\E\sigma'_x|/2\) for monotonically coupled \(\pm1\) spins. Worldlines take values in a Polish space in which only the two constant paths carry positive mass. The proof follows the classical route and replaces each use of finiteness. We list the steps and mark the adaptations.

\begin{enumerate}
\item \emph{Finite-volume decay} (Proposition~\ref{prop:box} at \(\lambda=0\), Theorem~\ref{thm:decay} at \(\lambda\ne0\)). Bj\"ornberg and Grimmett prove exponential decay of the infinite-volume two-point function for \(J/h<\rho_s(\beta h)\) \cite[Theorem~6.2]{bg}. We need decay of the plus-boundary magnetization in finite boxes. We encode the plus boundary as a single extra vertex without transverse field and apply the space--time Lieb inequality of \cite[Lemma~4.8]{bg} (Lieb's refinement \cite{lieb} of Simon's inequality \cite{simon}), with domain monotonicity from \cite[Lemma~2.2.22]{bj}. In a nonzero field we use Theorem~\ref{thm:decay} instead. From the next step on, the proof uses only the decay property~\eqref{eq:bd} of Section~\ref{sec:spatial}, and the field enters only through the constants.
\item \emph{Weak mixing for all finite sets} (Proposition~\ref{prop:wm}). In place of the binary identity used for the classical Ising model \cite[(3.7)]{mos}, we couple the plus measure and the measure with arbitrary boundary condition monotonically by Strassen's theorem and smooth the resulting boundary discrepancy with bounded density ratios.
\item \emph{Strong mixing on squares} (Proposition~\ref{prop:mos}). We run the surgery argument of Martinelli, Olivieri and Schonmann \cite[Section~2]{mos}. Their product surgery on the sets \(A_i\), which uses a lower bound on the probability of single configurations, is replaced by a maximal coupling; bounded density ratios give a success probability that is uniform in the scale because \(|A_i|\) is bounded in two dimensions.
\item \emph{Uniform spectral gap} (Proposition~\ref{prop:gap}). We follow Martinelli and Olivieri \cite[Theorem~4.1]{mo1}, with measurable maximal block couplings, an explicit covering of squares and tori, and the passage from block gap to single-site gap by a bounded-perturbation argument.
\item \emph{Stretched-exponential decay of the monotone discrepancy} (Proposition~\ref{prop:stretched}). In \cite[Theorem~4.2]{mo1}, localization uses a monotone coupling and an estimate of Stroock and Zegarlinski. We localize with the censoring inequality of Martinelli and Wouts \cite[Proposition~4.6]{mw}, use the atom of the measure at the constant plus path to start the \(L^2\) relaxation, and control the boundary effect with strong mixing on squares directly.
\item \emph{Holley's recursion} (Proposition~\ref{prop:holley}). For \(\pm1\) spins, the probability that two monotonically coupled copies disagree at a site equals half the difference of their magnetizations. For worldlines we use Lindvall's coupling of two stochastically ordered laws, which is monotone and maximal \cite[Section~2, (10)]{lindvall}, applied at every update as in his Markov-chain construction \cite[Section~3, (13)]{lindvall}. The new ingredient is a Borel choice of this coupling in the pair of local fields (Lemma~\ref{lem:lindvall}(iv)), which makes the coupled dynamics a Markov process. The disagreement probability after the last update of a site is the total variation distance between its two conditional laws, which bounded density ratios control by the difference of the neighbouring magnetizations.
\end{enumerate}

\paragraph{Finite-volume decay in a field.} Ott proves exponential weak mixing for the classical Ising model in a nonzero field in three steps \cite[Section~6]{ott}: he compares the plus boundary condition with the free one through exponential decay of truncated correlations, compares the free boundary condition with the minus one through the random-cluster representation with a field, and shows that under the minus boundary condition the cluster of the boundary does not reach the centre of the box. We follow this strategy in space--time, for \(\lambda>0\).
\begin{enumerate}
\item \emph{Plus versus free} (Lemma~\ref{lem:plusfree}). Crawford and Ioffe prove exponential decay of truncated correlations of the quantum model in a positive longitudinal field, on tori and uniformly in \(\beta\) \cite[Theorem~A and Lemma~5.1]{ci}. Interpolating between the free and the plus boundary condition produces a site-dependent field that is at least \(\lambda\). We derive the representation on which their proof rests on every finite graph with edge- and site-dependent intensities, identify their imaginary-time correlations with path covariances through a Feynman--Kac formula at unequal times, and check that their proof applies on boxes with such fields (Appendix~\ref{app:ci}).
\item \emph{Free versus minus} (Lemma~\ref{lem:freeminus}). The minus measure is the space--time random-cluster measure with a field, tilted by a function of the boundary cluster \(C_\partial\), the continuum version of Ott's representation \cite[(14)]{ott}. Given \(C_\partial\), the rest of the configuration is the free random-cluster measure on the complement. In continuous time this requires conditioning on a random closed set; we obtain it as an exact disintegration from the multivariate Mecke equation for Poisson processes \cite[Theorem~4.4]{lp} (Proposition~\ref{prop:markov}).
\item \emph{The boundary cluster} (Proposition~\ref{prop:boundary}). Under the minus boundary condition the boundary cluster pays \(e^{-2\lambda|C_\partial|}\) for its space--time volume, while closing all bridges to the boundary costs only \(e^{-O(N)}\). We first use this to reduce to boundedly many disjoint crossings of the annulus \(Q_N\setminus Q_{N/2}\), and then close the bridges at a vertex cut of bounded size, whose position costs only polynomial entropy. The argument is self-contained.
\end{enumerate}

\noindent The same estimates give the following equilibrium and spectral statements. Here \(\|\cdot\|\) is the \(\ell^\infty\) norm on \(\Z^2\), \(\dout\Lambda=\{z\notin\Lambda: z\sim x\text{ for some }x\in\Lambda\}\), and \(\mu^\tau_{\Lambda,\Delta}\) is the marginal of \(\mu^\tau_\Lambda\) on \(\Sigma^\Delta\).

\begin{theorem}\label{thm:byproducts}
Under the hypothesis of Theorem~\ref{thm:main} or of Theorem~\ref{thm:field} there are \(C,c,m_o>0\), depending only on \((\beta,J,h,\lambda)\), such that:
\begin{enumerate}
\item[(a)] \emph{(weak mixing)} for every finite \(\Lambda\subset\Z^2\), \(\Delta\subset\Lambda\) and \(\tau,\tau'\in\Sigma^{\Z^2\setminus\Lambda}\),
\(\TV{\mu^\tau_{\Lambda,\Delta}-\mu^{\tau'}_{\Lambda,\Delta}}\le C\sum_{x\in\Delta}\sum_{v\in\dout\Lambda}e^{-c\|x-v\|}\);
\item[(b)] \emph{(spectral gap)} the spectral gap of the continuous-time chain is at least \(m_o\) on every square, with any boundary worldlines, and on every torus;
\item[(c)] \emph{(strong mixing)} for every square \(\Lambda\), \(\Delta\subset\Lambda\), \(y\notin\Lambda\) and \(\tau,\tau'\) that agree off \(y\),
\(\TV{\mu^\tau_{\Lambda,\Delta}-\mu^{\tau'}_{\Lambda,\Delta}}\le C|\Delta|\,e^{-c\,\dist(\Delta,y)}\).
\end{enumerate}
\end{theorem}

Section~\ref{sec:setting} collects the single-site and finite-volume tools, including the coupling. Section~\ref{sec:spatial} proves the spatial mixing statements from the decay property~\eqref{eq:bd}, and Section~\ref{sec:dynamics} the dynamical ones together with Theorems~\ref{thm:main}, \ref{thm:field} and~\ref{thm:byproducts}. Section~\ref{sec:field} proves Theorem~\ref{thm:decay}; the representation formulas and the measure-theoretic facts it uses are proved in Appendices~\ref{app:ci} and~\ref{app:rc}. Section~\ref{sec:remarks} contains remarks on the scope.

\section{Worldlines, Gibbs measures and couplings}\label{sec:setting}

Throughout, \(J,h>0\), \(\beta\in(0,\infty)\) and the longitudinal field \(\lambda\in\R\) are fixed, \(\|x\|\) is the \(\ell^\infty\) norm on \(\Z^2\), and \(x\sim y\) means \(\|x-y\|_1=1\). For finite \(A\subset\Z^2\) let \(\dout A=\{z\notin A:z\sim x\text{ for some }x\in A\}\), \(\din A=\{x\in A:x\sim z\text{ for some }z\notin A\}\), and let \(n_\partial(A)\) be the number of bonds \(\{x,z\}\) with \(x\in A\), \(z\notin A\). Total variation is \(\TV{\nu-\nu'}=\sup_E|\nu(E)-\nu'(E)|\).

\subsection{Worldlines and their order}

We give \(\Sigma\) the Skorokhod \(J_1\) topology inherited from the c\`adl\`ag paths on \([0,\beta]\), which is Polish \cite[Section~2.2]{mw}, \cite[Section~12]{billingsley}; \(\Sigma\) is closed in it because evaluation at \(0\) and at \(\beta\) is continuous. Write \(\sigma\le\sigma'\) if \(\sigma(s)\le\sigma'(s)\) for all \(s\). For c\`adl\`ag paths this is equivalent to the inequality for almost every \(s\), which is the order used in \cite{mw}. The set \(\{(\sigma,\sigma'):\sigma\le\sigma'\}\) is closed in \(\Sigma\times\Sigma\): \(J_1\) convergence implies pointwise convergence at the continuity points of the limit \cite[Section~12]{billingsley}, which are all but countably many, so a limit of ordered pairs is ordered almost everywhere and hence everywhere by right continuity and periodicity. The same holds for the coordinatewise order on \(\Sigma^A\), \(A\) finite. A measurable \(f\) on \(\Sigma^A\) is increasing if \(\sigma\le\sigma'\) implies \(f(\sigma)\le f(\sigma')\), and for probability measures we write \(\nu\preccurlyeq\nu'\) if \(\nu(f)\le\nu'(f)\) for every bounded measurable increasing \(f\).

For \(\sigma,\tau\in\Sigma\) let \(\sigma\bullet\tau=\int_0^\beta\sigma\tau\dd s\) and \(\|\sigma-\tau\|_1=\int_0^\beta|\sigma-\tau|\dd s\). The inclusion \(\Sigma\to L^1[0,\beta]\) is continuous, since \(J_1\) convergence gives convergence almost everywhere. If \(\sigma\le\sigma'\) then \(\|\sigma'-\sigma\|_1=(\sigma'-\sigma)\bullet\one\), where \(\one\) is the constant path \(+1\).

\subsection{Gibbs measures and dynamics}

For a bounded measurable \(g\colon[0,\beta]\to\R\) (a longitudinal field) let \(\mu_g(\dd\zeta)=e^{g\bullet\zeta}\varphi(\dd\zeta)/Z_g\) on \(\Sigma\). The measures \eqref{eq:mu} are defined for every finite \(A\subset\Z^2\) and \(\eta\in\Sigma^{\Z^2\setminus A}\). They are the periodic path-integral measures of Martinelli and Wouts \cite[Section~2.2]{mw} on the graph \(A\), with transverse field \(h\), coupling \(J\) and site- and time-dependent longitudinal field \(\lambda+J\sum_{z\notin A,z\sim x}\eta_z(s)\) at \(x\in A\).\footnote{In \cite{mw} the transverse field is called \(\lambda\), the longitudinal field \(h\), and the coupling is \(1\); rescaling time by \(J\) removes the coupling. In \cite{bg} the coupling is called \(\lambda\), the transverse field \(\delta\), and the longitudinal field \(\gamma\).} The density of \(\mu^\eta_A\) with respect to the product measure \(\varphi^{\otimes A}\) factorizes over subsets, which gives the DLR property: for \(B\subset A\), the conditional law of \(\sigma_B\) given \(\sigma_{A\setminus B}\) under \(\mu^\eta_A\) is \(\mu^{(\sigma_{A\setminus B},\eta)}_B\) (compare \cite[Proposition~2.1]{mw}). We write \(\mu^\eta_{A,B}\) for the marginal of \(\mu^\eta_A\) on \(\Sigma^B\). For a single site, \(\mu^\eta_{\{x\}}=\mu_g\) with \(g=\lambda+J\sum_{z\sim x}\eta_z\), so \(|g|\le4J+|\lambda|\).

Let \(\Lambda\) be a square with boundary worldlines \(\tau\), or a torus, and \(\mu=\mu^\tau_\Lambda\). For \(\sigma\in\Sigma^\Lambda\) and \(x\in\Lambda\) put \(h_x(\sigma)=\lambda+J\sum_{z\sim x}\sigma_z\), with \(\sigma_z=\tau_z\) for \(z\notin\Lambda\), and let \(\mu_x f(\sigma)=\int f(\sigma_{\Lambda\setminus x},\zeta)\,\mu_{h_x(\sigma)}(\dd\zeta)\). The worldline heat-bath kernel is \(P=n^{-1}\sum_{x\in\Lambda}\mu_x\). The continuous-time chain has generator \(\mathcal L=\sum_x(\mu_x-I)\) and semigroup \(P_t=e^{t\mathcal L}\) \cite[Section~4.1]{mw}; it is \(P\) run at the jump times of a Poisson process of rate \(n\). Each \(\mu_x\) is an orthogonal projection in \(L^2(\mu)\), so both chains are reversible, the Dirichlet form is \(\mathcal E(f)=\sum_x\mu[\Var_{\mu_x}(f)]\), and \(\gap(\Lambda,\tau)=\inf\{\mathcal E(f)/\Var_\mu(f)\}\) over nonconstant \(f\in L^2(\mu)\).

\begin{lemma}[Monotonicity and censoring \cite{mw}]\label{lem:mw}
The following hold for the measures and dynamics above.
\begin{enumerate}
\item[(a)] If \(g\le g'\) almost everywhere then \(\mu_g\preccurlyeq\mu_{g'}\) \cite[Theorem~3.2]{mw}; and \(\mu_g(fk)\ge\mu_g(f)\mu_g(k)\) for bounded increasing \(f,k\) \cite[Corollary~3.3]{mw}.
\item[(b)] For bounded measurable increasing \(f\) on \(\Sigma^\Lambda\) and \(t\ge0\), \(P_tf\) is increasing, and \(P_tf(\xi)\) does not decrease when the boundary worldlines increase \cite[Proposition~4.3]{mw}.
\item[(c)] If \(\eta\le\xi\) then \(\mu^\eta_A\preccurlyeq\mu^\xi_A\) \cite[Corollary~4.4]{mw}.
\item[(d)] For \(A\subset\Lambda\) let \(P^A_t\) be the dynamics in which only the sites of \(A\) are updated. Then \(\delta_+P_t\preccurlyeq\delta_+P^A_t\) and \(\delta_-P^A_t\preccurlyeq\delta_-P_t\), where \(\pm\) are the constant configurations \cite[Proposition~4.6 and Remark~4.7]{mw}.
\end{enumerate}
\end{lemma}

Part (d) is the extension by Martinelli and Wouts of the censoring inequality of Peres and Winkler \cite{pw}. Martinelli and Wouts state (a) for both the periodic and the free imaginary-time boundary condition; their Section~4 is written for the free one, but uses the single-site measures only through (a) (in their Lemmas~4.8 and~4.9 and before their Proposition~4.3) and, for (c), through the lower bound on the mass of the constant path in \cite[Proposition~4.1]{mw}, which Lemma~\ref{lem:atom} below provides; so their proofs of (b)--(d) apply verbatim to the periodic measures used here. The statement for \(\delta_-\) in (d) follows by applying the one for \(\delta_+\) to the image of the model under \(\sigma\mapsto-\sigma\), which maps \(\tau\) to \(-\tau\) and \(\lambda\) to \(-\lambda\).

\subsection{Bounded density ratios and atoms}

\begin{lemma}\label{lem:rn}
Let \(A\) be finite, \(\eta,\xi\in\Sigma^{\Z^2\setminus A}\) and \(a=J\sum_{x\in A,\,z\notin A,\,x\sim z}\|\eta_z-\xi_z\|_1\le2J\beta n_\partial(A)\). Then \(\dd\mu^\eta_A/\dd\mu^\xi_A\in[e^{-2a},e^{2a}]\), hence
\[
 \TV{\mu^\eta_A-\mu^\xi_A}\le1-e^{-2a}\le2a,\qquad 1-\TV{\mu^\eta_A-\mu^\xi_A}\ge e^{-2a}\ge e^{-4J\beta n_\partial(A)}.
\]
Likewise \(\TV{\mu_g-\mu_{g'}}\le1-e^{-2\|g-g'\|_1}\le2\|g-g'\|_1\).
\end{lemma}

\begin{proof}
The ratio of the unnormalized densities is \(\exp(J\sum\sigma_x\bullet(\eta_z-\xi_z))\in[e^{-a},e^a]\), so the ratio of the partition functions lies in the same interval and the normalized ratio \(r\) in \([e^{-2a},e^{2a}]\). Then \(\TV{\mu^\eta_A-\mu^\xi_A}=\int(1-r)_+\dd\mu^\xi_A\le1-e^{-2a}\) and \(1-\TV{\mu^\eta_A-\mu^\xi_A}=\int\min(r,1)\dd\mu^\xi_A\ge e^{-2a}\). The single-site case is identical, since \(|g\bullet\zeta-g'\bullet\zeta|\le\|g-g'\|_1\).
\end{proof}

\begin{lemma}\label{lem:atom}
\(\varphi(\sigma\equiv+)=\varphi(\sigma\equiv-)=p_h:=e^{-\beta h}/(1+e^{-2\beta h})\). For finite \(A\subset\Z^2\) (or a torus) and any \(\eta\), the density of \(\mu^\eta_A\) with respect to \(\varphi^{\otimes A}\) lies in \([e^{-w_A},e^{w_A}]\) with \(w_A=(8J+2|\lambda|)\beta|A|\), and \(\mu^\eta_A(\sigma_x\equiv+\ \forall x\in A)\ge e^{-A_0|A|}\) with \(A_0=(8J+2|\lambda|)\beta+\log(1/p_h)\); the same holds for \(-\).
\end{lemma}

\begin{proof}
A path has no flip with probability \(e^{-\beta h}\) and an even number of flips with probability \((1+e^{-2\beta h})/2\), which gives \(p_h\). If \(E_{\mathrm{int}}\) is the set of bonds inside \(A\), then \(2|E_{\mathrm{int}}|+n_\partial(A)=4|A|\), and each bond term in \eqref{eq:mu} lies in \([-J\beta,J\beta]\), so the bond terms have oscillation at most \(2J\beta(|E_{\mathrm{int}}|+n_\partial(A))\le8J\beta|A|\); the field term has oscillation at most \(2|\lambda|\beta|A|\). This bounds the normalized density by \(e^{\pm w_A}\), and \(\mu^\eta_A(\sigma\equiv+)\ge e^{-w_A}p_h^{|A|}\).
\end{proof}

\subsection{Monotone maximal couplings}

\begin{lemma}[Strassen's theorem]\label{lem:strassen}
If \(\nu\preccurlyeq\nu'\) on \(\Sigma^A\), \(A\) finite, there is a coupling \(\pi\) of \(\nu\) and \(\nu'\) with \(\pi(\sigma\le\sigma')=1\).
\end{lemma}

This is Strassen's theorem \cite{strassen} on a Polish space with a closed order, in the form stated and proved by Lindvall \cite[Section~1, (2)]{lindvall}; \(\Sigma^A\) is Polish and its order is closed.

Lindvall also showed that the coupling can be chosen to be maximal \cite[Section~2]{lindvall}. We need this for the single-site laws, with the additional property that the choice depends measurably on the pair of fields. Fix \(M>0\) and let
\[
 \mathcal T_M=\{(g,g')\in L^1[0,\beta]^2:-M\le g\le g'\le M\text{ a.e.}\},
\]
a closed subset of \(L^1\times L^1\), hence Polish. Give the space \(\mathcal P(\Sigma\times\Sigma)\) of probability measures the weak topology; it is Polish.

\begin{lemma}[Lindvall's coupling, chosen measurably]\label{lem:lindvall}
For \((g,g')\in\mathcal T_M\) there is a coupling \(\pi_{g,g'}\) of \(\mu_g\) and \(\mu_{g'}\) such that
\begin{enumerate}
\item[(i)] \(\pi_{g,g'}(\sigma\le\sigma')=1\);
\item[(ii)] \(\pi_{g,g'}(\sigma\ne\sigma')=\TV{\mu_g-\mu_{g'}}\);
\item[(iii)] \(\pi_{g,g'}\) is concentrated on the diagonal if \(g=g'\) a.e.;
\item[(iv)] the map \((g,g')\mapsto\pi_{g,g'}\) from \(\mathcal T_M\) to \(\mathcal P(\Sigma\times\Sigma)\) is Borel.
\end{enumerate}
\end{lemma}

Parts (i)--(iii) are Lindvall's theorem \cite[Section~2, Theorem and (10)]{lindvall} for the stochastically ordered pair \(\mu_g\preccurlyeq\mu_{g'}\) of Lemma~\ref{lem:mw}(a); we include his short argument in our notation. Part (iv) is the new point.

\begin{proof}
Let \(\nu=\mu_g\), \(\nu'=\mu_{g'}\), \(r=\dd\nu'/\dd\nu\) and \(p=\TV{\nu-\nu'}=\nu((1-r)_+)=\nu((r-1)_+)\). If \(p=0\) take the diagonal coupling. Otherwise put \(\gamma=\min(1,r)\nu\), \(\alpha=p^{-1}(1-r)_+\nu\) and \(\alpha'=p^{-1}(r-1)_+\nu\), so that \(\nu=\gamma+p\alpha\) and \(\nu'=\gamma+p\alpha'\). Since \((r-1)_+-(1-r)_+=r-1\), we have \(\alpha'-\alpha=p^{-1}(\nu'-\nu)\), so \(\alpha\preccurlyeq\alpha'\) follows from \(\nu\preccurlyeq\nu'\). By Lemma~\ref{lem:strassen} there is a coupling \(\kappa\) of \(\alpha,\alpha'\) with \(\kappa(\sigma\le\sigma')=1\). Then \(\pi=(\mathrm{id},\mathrm{id})_\#\gamma+p\kappa\) couples \(\nu\) and \(\nu'\), satisfies (i), and \(\pi(\sigma\ne\sigma')\le p\). Every coupling has \(\pi(\sigma\ne\sigma')\ge p\), which gives (ii), and (iii) is the case \(p=0\).

For (iv), let \(F(g,g')\subset\mathcal P(\Sigma\times\Sigma)\) be the set of couplings \(\pi\) of \(\mu_g,\mu_{g'}\) with \(\pi(\sigma\le\sigma')=1\) and \(\pi(D)\ge1-\TV{\mu_g-\mu_{g'}}\), where \(D\) is the diagonal. By (i)--(ii), \(F\) has nonempty values, and every element of \(F(g,g')\) satisfies (i)--(iii). By Lemma~\ref{lem:rn}, \((g,g')\mapsto(\mu_g,\mu_{g'})\) is continuous into total variation, so \(\TV{\mu_g-\mu_{g'}}\) is continuous on \(\mathcal T_M\). If \(t_k\to t\) in \(\mathcal T_M\), \(\pi_k\in F(t_k)\) and \(\pi_k\to\pi\) weakly, then the marginals of \(\pi\) are those of \(t\), and since \(\{\sigma\le\sigma'\}\) and \(D\) are closed, \(\pi(\sigma\le\sigma')\ge\limsup\pi_k(\sigma\le\sigma')=1\) and \(\pi(D)\ge\limsup\pi_k(D)\ge1-\TV{\mu_g-\mu_{g'}}\); so \(\pi\in F(t)\). If \(t_k\to t\), the marginals of the elements of \(\bigcup_kF(t_k)\) form convergent, hence tight, families, so \(\bigcup_kF(t_k)\) is tight and relatively compact. Consequently each \(F(t)\) is compact, and for every closed \(C\subset\mathcal P(\Sigma\times\Sigma)\) the set \(\{t:F(t)\cap C\ne\emptyset\}\) is sequentially closed, hence closed. Every open set of the metrizable space \(\mathcal P(\Sigma\times\Sigma)\) is a countable union of closed sets, so \(\{t:F(t)\cap U\ne\emptyset\}\) is Borel for every open \(U\). The Kuratowski--Ryll-Nardzewski selection theorem \cite{krn} gives a Borel selector \(t\mapsto\pi_t\in F(t)\).
\end{proof}

\paragraph{The coupled dynamics.} Fix \(\Lambda\) and \(\tau\). If \(\sigma\le\sigma'\) in \(\Sigma^\Lambda\), then \(h_x(\sigma)\le h_x(\sigma')\) and both are bounded by \(M=4J+|\lambda|\); moreover \(\sigma\mapsto h_x(\sigma)\in L^1\) is continuous. The \emph{coupled dynamics} started from an ordered pair gives every site a rate-one Poisson clock; when \(x\) rings, \((\sigma_x,\sigma'_x)\) is replaced by a sample of \(\pi_{h_x(\sigma),h_x(\sigma')}\). Formally, it is the Markov chain with the Borel kernel \(K((\sigma,\sigma'),\cdot)=n^{-1}\sum_x(\text{resample }x\text{ from }\pi_{h_x(\sigma),h_x(\sigma')})\), run at the jump times of a Poisson process of rate \(n\). It has the following properties.
\begin{enumerate}
\item[(P0)] Each coordinate is the continuous-time worldline heat-bath chain.
\item[(P1)] The pair stays ordered.
\item[(P2)] At an update of \(x\), the conditional probability that \(\sigma_x\ne\sigma'_x\) afterwards is \(\TV{\mu_{h_x(\sigma)}-\mu_{h_x(\sigma')}}\le2\|h_x(\sigma)-h_x(\sigma')\|_1\).
\item[(P3)] If \(\sigma_z=\sigma'_z\) for all \(z\sim x\), an update at \(x\) leaves \(\sigma_x=\sigma'_x\).
\end{enumerate}
This is the continuous-time form, for the heat-bath kernel, of the monotone Markov coupling that Lindvall attributes to Kamae, Krengel and O'Brien \cite[Theorem~2]{kko}, made maximal at every step as in \cite[Section~3, (12)--(13)]{lindvall}. It replaces a grand coupling, which is not known to exist for worldlines \cite[Remark~4.5]{mw}: all uses of a coupling below concern pairs of ordered configurations. The same construction applies to two dynamics with ordered boundary worldlines \(\tau\le\tau'\) started from an ordered pair.

\subsection{Maximal couplings and block gaps}

\begin{lemma}\label{lem:maxcoupling}
Let \(Q\) be finite, \(B\subset Q\), and \(\nu,\nu'\) probability measures on \(\Sigma^Q\) with positive densities \(f,f'\) with respect to \(\varphi^{\otimes Q}\). There is a coupling \(\pi\) of \(\nu,\nu'\) with \(\pi(\sigma_B\ne\sigma'_B)=\TV{\nu_B-\nu'_B}\), which is concentrated on the diagonal if \(\nu=\nu'\), and which is a probability kernel in any parameter on which \(f,f'\) depend jointly measurably.
\end{lemma}

\begin{proof}
Let \(f_B,f'_B\) be the densities of the \(B\)-marginals and \(p=\TV{\nu_B-\nu'_B}\). Couple the \(B\)-marginals by
\[
 \kappa(\dd u,\dd v)=(f_B\wedge f'_B)(u)\,\varphi^{\otimes B}(\dd u)\,\delta_u(\dd v)+p^{-1}(f_B-f'_B)_+(u)\,(f'_B-f_B)_+(v)\,\varphi^{\otimes B}(\dd u)\,\varphi^{\otimes B}(\dd v)
\]
(omit the second term if \(p=0\)), and given \((\sigma_B,\sigma'_B)=(u,v)\), couple the conditional laws \(\nu(\cdot\mid\sigma_B=u)\) and \(\nu'(\cdot\mid\sigma_B=v)\) on \(\Sigma^{Q\setminus B}\) by the same formula with \(B\) replaced by \(Q\setminus B\). The marginals are correct because \(\nu=\int\nu_B(\dd u)\nu(\cdot\mid\sigma_B=u)\), \(\kappa(u\ne v)=p\), and no coupling does better on \(B\). All densities involved are explicit integrals of \(f,f'\).
\end{proof}

\begin{lemma}[Block gap]\label{lem:blockgap}
For every finite \(A\subset\Z^2\) (or a torus) and \(\eta\), the heat-bath dynamics on \(A\) with boundary worldlines \(\eta\) has \(\gap\ge e^{-2w_A-w_1}\), where \(w_A=(8J+2|\lambda|)\beta|A|\) and \(w_1=(8J+2|\lambda|)\beta\).
\end{lemma}

\begin{proof}
Write \(\mu=\mu^\eta_A\). By Lemma~\ref{lem:atom} its density with respect to \(\varphi^{\otimes A}\) lies in \([e^{-w},e^w]\), \(w=w_A\), and the density of each single-site conditional law \(\mu_x\) with respect to \(\varphi\) lies in \([e^{-w_1},e^{w_1}]\), since its field is bounded by \(4J+|\lambda|\). For bounded \(f\), \(\Var_\mu f\le\mu((f-\varphi^{\otimes A}f)^2)\le e^w\Var_{\varphi^{\otimes A}}f\). The Efron--Stein inequality \cite{efronstein} for the product measure gives \(\Var_{\varphi^{\otimes A}}f\le\sum_x\varphi^{\otimes A}[\Var_{\varphi_x}f]\), where \(\varphi_x\) integrates the coordinate \(x\) only. Next \(\Var_{\varphi_x}f=\inf_c\varphi_x((f-c)^2)\le e^{w_1}\Var_{\mu_x}f\), and \(\varphi^{\otimes A}[k]\le e^w\mu[k]\) for \(k\ge0\). Altogether \(\Var_\mu f\le e^{2w+w_1}\mathcal E(f)\).
\end{proof}

This is the bounded-perturbation argument of Holley and Stroock \cite{hs}; Martinelli and Wouts give a bound of the same form \cite[Proposition~4.2(1)]{mw}. It replaces the use of \cite[Lemma~2.3]{sz} for finite spin spaces in \cite[(4.5)]{mo1}.

\section{Spatial mixing}\label{sec:spatial}

Let \(Q_R=\{x\in\Z^2:\|x\|\le R\}\). The spatial and dynamical arguments use the equilibrium only through the following finite-volume decay property:
\begin{equation*}
 \mu^+_{Q_R}(\sigma_0\bullet\one)-\mu^-_{Q_R}(\sigma_0\bullet\one)\le C_{\mathrm{BD}}\,e^{-\alpha_{\mathrm{BD}}R}\qquad(R\ge1),\tag{BD}\label{eq:bd}
\end{equation*}
for some constants \(C_{\mathrm{BD}},\alpha_{\mathrm{BD}}>0\). Proposition~\ref{prop:box} below gives \eqref{eq:bd} when \(\lambda=0\) and \(J/h<\rho_c(\beta h)\), and Theorem~\ref{thm:decay}, integrated over \(s\in[0,\beta]\), gives it with \(C_{\mathrm{BD}}=\beta C\) and \(\alpha_{\mathrm{BD}}=\nu\) whenever \(\lambda\ne0\). From Section~\ref{sec:wm} on we assume \eqref{eq:bd}, and constants depend only on \((\beta,J,h,\lambda)\) and on \(C_{\mathrm{BD}},\alpha_{\mathrm{BD}}\).

\subsection{Decay in finite boxes at zero field}

In this subsection \(\lambda=0\) and \(J/h<\rho_c(\beta h)\). Since \(\rho_c=\rho_s\) \cite[Theorem~6.6]{bg}, this is the hypothesis \(J/h<\rho_s(\beta h)\) of \cite[Theorem~6.2]{bg}; we use \(\rho_s\le\rho_c\) \cite[(6.11)]{bg} below.

We use the space--time Ising model of Bj\"ornberg and Grimmett on a finite graph \(G=(V,E)\) with circle \(S=[0,\beta)\) of length \(\beta\) \cite[Section~2.2]{bg}. It allows bounded measurable bridge intensities on \(E\times S\) and death intensities on \(V\times S\), with no ghost field \cite[Section~3.1]{bg}. Its partition function sums, for a Poisson set \(D\) of deaths, over the spin assignments to the maximal death-free intervals, with weight \(\exp\bigl(\sum_{e=uv}\int\lambda_e(t)\sigma_{(u,t)}\sigma_{(v,t)}\dd t\bigr)\) \cite[(2.2)]{bg}. A path with flips exactly at a finite set \(F\) is compatible with every \(D\supset F\), and integrating out the deaths at which the path does not flip leaves the density \(\prod_{t\in F}\delta(t)\) with respect to the flip times. With death rate \(h\) this is the a priori measure \(\varphi\) up to a constant, so the space--time Ising measure with coupling \(J\) on the square lattice is \eqref{eq:mu}.

\begin{proposition}[Finite-volume decay]\label{prop:box}
Let \(\alpha>0\) be the decay rate of \cite[Theorem~6.2]{bg} at \((\rho,b)=(J/h,\beta h)\). For every finite \(\Lambda\subset\Z^2\) containing \(0\) and every \(s\in[0,\beta]\),
\[
 0\le\mu^+_\Lambda(\sigma_0(s))\le2e^{4\beta h}\,|\din\Lambda|\,e^{-\alpha(d-1)},\qquad d=\dist_\infty(0,\Z^2\setminus\Lambda),
\]
and \(\mu^-_\Lambda(\sigma_0(s))=-\mu^+_\Lambda(\sigma_0(s))\). Consequently, for the square \(Q_R=\{x:\|x\|\le R\}\), \(R\ge1\),
\[
 \mu^+_{Q_R}(\sigma_0\bullet\one)-\mu^-_{Q_R}(\sigma_0\bullet\one)\le32\beta e^{4\beta h}R\,e^{-\alpha R}.
\]
\end{proposition}

\begin{proof}
Let \(G'\) be the graph with vertex set \(\Lambda\cup\{g\}\), where \(g\) is a new vertex, the nearest-neighbour edges inside \(\Lambda\), and one edge \(xg\) for every \(x\in\din\Lambda\). Give the edges inside \(\Lambda\) bridge intensity \(J\), the edge \(xg\) intensity \(Jk_x\) with \(k_x=|\{z\notin\Lambda:z\sim x\}|\), and the vertices death intensity \(h\) on \(\Lambda\) and \(0\) at \(g\). There are almost surely no deaths at \(g\), so \(\sigma_g\) is a constant \(\pm1\), and given \(\sigma_g=+1\) the law of the paths on \(\Lambda\) is \(\mu^+_\Lambda\). By the global spin-flip symmetry, \(\mu^-_\Lambda(\sigma_0(s))=-\mu^+_\Lambda(\sigma_0(s))\) and \(\langle\sigma_a\sigma_b\rangle_{G'}=\mu^+_\Lambda(\sigma_0(s))\) for \(a=(0,s)\) and any \(b=(g,s')\).

The set \(T=\din\Lambda\times S\) is closed, and every lattice path from \(a\) to \(b\) crosses an edge \(xg\) with \(x\in\din\Lambda\), so \(T\) separates \(a\) from \(b\). Each point of \(T\) lies in a closed subinterval of \(T\) of length \(\beta/2\), so \(T\) is \((\beta/2)\)-fat. The points separated from \(b\) by \(T\) form \(U=\Lambda\times S\), and the measure restricted to \(U\) is the space--time Ising measure on \(\Lambda\times S\) with free boundary condition, which we denote \(\langle\cdot\rangle^{\mathrm f}_\Lambda\). The Lieb inequality \cite[Lemma~4.8, (4.35)]{bg}, with \(\varepsilon=\beta/2\) and death intensities bounded by \(h\), and the bound \(\langle\sigma_x\sigma_b\rangle_{G'}\le1\) give
\[
 \mu^+_\Lambda(\sigma_0(s))\le\frac2\beta e^{4\beta h}\int_T\langle\sigma_a\sigma_x\rangle^{\mathrm f}_\Lambda\dd x.
\]
Domain monotonicity \cite[Lemma~4.4, (4.13)]{bg}, proved in \cite[Lemma~2.2.22, (2.2.36)]{bj}, gives \(\langle\sigma_a\sigma_x\rangle^{\mathrm f}_\Lambda\le\langle\sigma_a\sigma_x\rangle^{\mathrm f}_{[-k,k]^2}\) whenever \(\Lambda\subset[-k,k]^2\); one removes the set \(([-k,k]^2\setminus\Lambda)\times S\), a finite union of intervals. As \(k\to\infty\) the right side increases to the infinite-volume free-boundary state \(\langle\sigma_a\sigma_x\rangle^{\mathrm f,\beta}\) \cite[(6.8)]{bg}. Since \(J/h<\rho_s\le\rho_c\), the spontaneous magnetization vanishes and this state equals \(\langle\cdot\rangle^\beta_+\) \cite[(6.3)]{bg}. By \cite[Theorem~6.2, (6.12)]{bg} (see also \cite[Theorem~3.5.1]{bj}) and invariance under rotations of the circle, \(\langle\sigma_{(0,s)}\sigma_{(v,t)}\rangle^\beta_+\le e^{-\alpha\|v\|}\); the rescaling of time by \(h\) does not affect the spatial decay. Every \(v\in\din\Lambda\) has \(\|v\|\ge d-1\), and \(T\) has measure \(\beta|\din\Lambda|\), which proves the upper bound. Nonnegativity is the GKS inequality \cite[Lemma~4.3]{bg}, proved in \cite[Lemma~2.2.20]{bj}. For \(Q_R\) we have \(d=R+1\), \(|\din Q_R|=8R\), and \(\mu^+_{Q_R}(\sigma_0\bullet\one)-\mu^-_{Q_R}(\sigma_0\bullet\one)=2\int_0^\beta\mu^+_{Q_R}(\sigma_0(s))\dd s\).
\end{proof}

Bj\"ornberg and Grimmett prove the decay of the infinite-volume two-point function; Proposition~\ref{prop:box} is the corresponding statement for finite boxes with plus boundary condition, which is what the dynamical arguments need. In particular \eqref{eq:bd} holds with \(\alpha_{\mathrm{BD}}=\alpha/2\) and \(C_{\mathrm{BD}}=32\beta e^{4\beta h}\sup_{R\ge1}Re^{-\alpha R/2}\).

\subsection{Weak mixing in all finite volumes}\label{sec:wm}

\begin{proposition}[Weak mixing]\label{prop:wm}
Assume \eqref{eq:bd}. There are \(C_1,\alpha_1>0\) such that for every finite \(\Lambda\subset\Z^2\), \(\Delta\subset\Lambda\) and \(\tau,\tau'\),
\[
 \TV{\mu^\tau_{\Lambda,\Delta}-\mu^{\tau'}_{\Lambda,\Delta}}\le C_1\sum_{x\in\Delta}\sum_{v\in\dout\Lambda}e^{-\alpha_1\|x-v\|}.
\]
\end{proposition}

\begin{proof}
For \(y\in\Lambda\) let \(d_y=\dist_\infty(y,\Z^2\setminus\Lambda)\) and let \(Q_y\subset\Lambda\) be the square of \(\ell^\infty\)-radius \(d_y-1\) centred at \(y\). Put \(\alpha_2=\alpha_{\mathrm{BD}}\).

\emph{Step 1.} For every \(\tau\) and \(y\in\Lambda\),
\[
 e_y:=\mu^+_\Lambda(\sigma_y\bullet\one)-\mu^\tau_\Lambda(\sigma_y\bullet\one)\le\mu^+_\Lambda(\sigma_y\bullet\one)-\mu^-_\Lambda(\sigma_y\bullet\one)\le\mu^+_{Q_y}(\sigma_y\bullet\one)-\mu^-_{Q_y}(\sigma_y\bullet\one)\le C_2e^{-\alpha_2d_y}.
\]
The first inequality is Lemma~\ref{lem:mw}(c). For the second, by the DLR property \(\mu^+_\Lambda(\sigma_y\bullet\one)=\int\mu^+_\Lambda(\dd\eta)\,\mu^{(\eta,+)}_{Q_y}(\sigma_y\bullet\one)\), and the boundary worldlines \((\eta,+)\) of \(Q_y\) are at most \(+\), so Lemma~\ref{lem:mw}(c) bounds the integrand by \(\mu^+_{Q_y}(\sigma_y\bullet\one)\); symmetrically for \(-\). The third follows from \eqref{eq:bd} and translation invariance when \(d_y\ge2\), and from the trivial bound \(2\beta\) when \(d_y=1\), with \(C_2=e^{\alpha_2}\max(2\beta,C_{\mathrm{BD}})\).

\emph{Step 2.} By Lemma~\ref{lem:mw}(c), \(\mu^\tau_\Lambda\preccurlyeq\mu^+_\Lambda\); let \((\eta,\eta')\) be a coupling with \(\eta\le\eta'\) almost surely (Lemma~\ref{lem:strassen}). By the DLR property, \(\mu^\tau_{\Lambda,\Delta}=\E\,\mu^{(\eta_{\Lambda\setminus\Delta},\tau)}_\Delta\) and \(\mu^+_{\Lambda,\Delta}=\E\,\mu^{(\eta'_{\Lambda\setminus\Delta},+)}_\Delta\). Convexity of the total variation distance and Lemma~\ref{lem:rn} give
\[
 \TV{\mu^\tau_{\Lambda,\Delta}-\mu^+_{\Lambda,\Delta}}\le2J\sum_{x\in\Delta}\sum_{z\sim x,\,z\notin\Delta}c_z,
\]
where \(c_z=\E\|\eta'_z-\eta_z\|_1=\E(\eta'_z-\eta_z)\bullet\one=e_z\) for \(z\in\Lambda\setminus\Delta\), using the order, and \(c_z=\|\one-\tau_z\|_1\le2\beta\) for \(z\notin\Lambda\).

\emph{Step 3.} Let \(x\in\Delta\) and \(z\sim x\). If \(z\in\Lambda\) then \(d_z\ge d_x-1\) and \(c_z\le C_2e^{\alpha_2}e^{-\alpha_2d_x}\); if \(z\notin\Lambda\) then \(d_x=1\) and \(c_z\le2\beta e^{\alpha_2}e^{-\alpha_2d_x}\). There is \(v\in\dout\Lambda\) with \(\|x-v\|=d_x\): take a point \(z_0\notin\Lambda\) with \(\|x-z_0\|=d_x\) and the first point outside \(\Lambda\) on a coordinate-monotone lattice path from \(x\) to \(z_0\). Hence \(e^{-\alpha_2d_x}\le\sum_{v\in\dout\Lambda}e^{-\alpha_2\|x-v\|}\). The triangle inequality through \(\mu^+_{\Lambda,\Delta}\) gives the claim with \(\alpha_1=\alpha_2\) and \(C_1=16Je^{\alpha_2}\max(C_2,2\beta)\).
\end{proof}

For finite spin spaces, the corresponding step \cite[Theorem~3.3(a), (3.7)]{mos} uses that, for binary spins under a grand monotone coupling, \(\PP(\sigma^-_x\ne\sigma^+_x)\) is determined by \(\mu^+_\Lambda(\sigma_x)-\mu^-_\Lambda(\sigma_x)\). Step~2 replaces it.

\subsection{Strong mixing on squares}

In this subsection, unlike the rest of the paper, \(L\) denotes the radius of a square rather than its side length. For a square \(\Lambda\) of radius \(L\) and boundary worldlines \(\tau,\tau'\) let \(Q_{\tau,\tau'}=\{x\in\Lambda:\|x-y\|\ge L^{1/2}\text{ for all }y\text{ with }\tau_y\ne\tau'_y\}\).

\begin{proposition}[Strong mixing on squares, after Martinelli, Olivieri and Schonmann]\label{prop:mos}
There are \(C_o,\gamma_o>0\) such that for every square \(\Lambda_L=\{\|x\|\le L\}\), every \(y\notin\Lambda_L\) and all \(\tau,\tau'\) that agree off \(y\),
\[
 \TV{\mu^\tau_{\Lambda_L,Q}-\mu^{\tau'}_{\Lambda_L,Q}}\le C_oe^{-\gamma_oL^{1/4}},\qquad Q=\{x\in\Lambda_L:\|x-y\|\ge L^{1/2}\},
\]
and for arbitrary \(\tau,\tau'\),
\begin{equation}\label{eq:sm-stretched}
 \TV{\mu^\tau_{\Lambda_L,Q_{\tau,\tau'}}-\mu^{\tau'}_{\Lambda_L,Q_{\tau,\tau'}}}\le8(L+1)\,C_oe^{-\gamma_oL^{1/4}}.
\end{equation}
The same holds for every translate of \(\Lambda_L\), and for every square of side at most \(L'-2\) in a torus \(\T_{L'}\).
\end{proposition}

\begin{proof}
We follow the proof of \cite[Proposition~2.1]{mos}, whose only input is weak mixing for all finite sets, here Proposition~\ref{prop:wm}. We recall the construction and indicate the changes; the interaction range is \(r=1\).

\emph{Surgeries.} Couplings are probability measures on \(\Sigma^{\Lambda_L}\times\Sigma^{\Lambda_L}\). A surgery on \(\Gamma\subset\Lambda_L\) is a probability kernel \(T(\eta,\xi;\cdot)\) that leaves \((\eta,\xi)\) unchanged off \(\Gamma\) and, on \(\Gamma\), is a coupling of \(\mu^\eta_\Gamma\) and \(\mu^\xi_\Gamma\). If \(\nu\) couples \(\mu^\tau_{\Lambda_L}\) and \(\mu^{\tau'}_{\Lambda_L}\), so does \(\bar\nu=\int\nu(\dd\eta,\dd\xi)T(\eta,\xi;\cdot)\), by the DLR property \cite[(2.3)--(2.4)]{mos}.

\emph{Geometry.} Fix an integer \(l_o\), to be chosen independently of \(L\), and for \(i=1,\dots,\lfloor L^{1/4}\rfloor\) let \(\Gamma_i=\{x\in\Lambda_L:\|x-y\|>(i-1)L^{1/4}\}\), \(D_i=\{x\in\Lambda_L:iL^{1/4}-1<\|x-y\|\le iL^{1/4}\}\), \(A_i=\{x\in D_i:\dist_\infty(x,\Z^2\setminus\Lambda_L)\le l_o\}\) and \(B_i=D_i\setminus A_i\). For large \(L\) at most one index \(i_o\) has \(D_{i_o}\) within distance \(L^{1/4}/2\) of a corner of \(\Lambda_L\). By \cite[facts (a), (b) in Section~2]{mos}, \(l_o\) can be chosen so that, for all large \(L\) and \(i\ne i_o\), \(C_1\sum_{u\in B_i,v\in\dout\Gamma_i}e^{-\alpha_1\|u-v\|}\le1/2\) and \(|A_i|=2l_o\).

\emph{Iteration.} Let \(\nu_1\) be any coupling of \(\mu^\tau_{\Lambda_L}\) and \(\mu^{\tau'}_{\Lambda_L}\), for instance the product coupling. For \(i=2,3,\dots\) set \(\nu_i=\nu_{i-1}\) if \(i=i_o\), and otherwise let \(\nu_i\) be the result of the following surgery \(T_i\) on \(\Gamma_i\) applied to \(\nu_{i-1}\).
\begin{itemize}
\item[(II.i)] If \(\eta=\xi\) on \(D_{i-1}\), the boundary worldlines of \(\Gamma_i\) coincide: they lie in \(D_{i-1}\) or outside \(\Lambda_L\), where \(\tau,\tau'\) differ only at \(y\), and \(y\) is not adjacent to \(\Gamma_i\) for \(i\ge2\) once \(L^{1/4}>1\). Then \(T_i\) resamples \(\Gamma_i\) from \(\mu^\eta_{\Gamma_i}\) and copies the result to both coordinates \cite[(2.8)]{mos}.
\item[(II.ii)] Otherwise let \(\tilde\nu_i\) be the coupling of \(\mu^\eta_{\Gamma_i}\) and \(\mu^\xi_{\Gamma_i}\) of Lemma~\ref{lem:maxcoupling} with \(B=B_i\). By Proposition~\ref{prop:wm} and the choice of \(l_o\), \(\tilde\nu_i(\tilde\eta_{B_i}=\tilde\xi_{B_i})=1-\TV{\mu^\eta_{\Gamma_i,B_i}-\mu^\xi_{\Gamma_i,B_i}}\ge1/2\), which is \cite[(2.9)]{mos}. Then resample \(A_i\) from the coupling of \(\mu^{\tilde\eta}_{A_i}\) and \(\mu^{\tilde\xi}_{A_i}\) of Lemma~\ref{lem:maxcoupling} with \(B=A_i\). This replaces the product surgery on \(A_i\) in \cite[(2.10)]{mos}.
\end{itemize}
The kernels are measurable by Lemma~\ref{lem:maxcoupling}. On the event \(\tilde\eta_{B_i}=\tilde\xi_{B_i}\), Lemma~\ref{lem:rn} shows that the second step makes the two configurations agree on \(A_i\) with probability at least \(e^{-4J\beta n_\partial(A_i)}\ge e^{-16J\beta|A_i|}=e^{-32J\beta l_o}\), whatever the boundary worldlines of \(A_i\). Hence
\[
 \inf_{\eta,\xi}T_i\bigl(\eta,\xi;\{\bar\eta_{D_i}=\bar\xi_{D_i}\}\bigr)\ge\tfrac12e^{-32J\beta l_o}=:\delta,
\]
uniformly in \(L\) and \(i\ne i_o\). This is \cite[(2.11)]{mos}, where the corresponding constant comes from a lower bound on the probability of single spin configurations, which does not exist here. As there, \(\delta\) does not depend on the scale because \(|A_i|\) is bounded in two dimensions.

Later steps do not change \(D_i\), and if \(D_i\) agree after step \(i\) and \(i+1\ne i_o\), step \(i+1\) is of type (II.i) and makes the configurations equal on \(\Gamma_{i+1}\). Let \(i_Q\) be the largest \(i\) with \(Q\subset\Gamma_i\), and \(I=\{2,\dots,i_Q-1\}\setminus\{i_o-1,i_o\}\). On \(\{\eta_Q\ne\xi_Q\}\) the configurations differ on \(D_i\) after step \(i\) for every \(i\in I\), so, as in \cite[(2.13)]{mos},
\[
 \nu_{i_Q}(\eta_Q\ne\xi_Q)\le\prod_{i\in I}\sup_{\eta,\xi}T_i\bigl(\eta,\xi;\{\bar\eta_{D_i}\ne\bar\xi_{D_i}\}\bigr)\le(1-\delta)^{i_Q-4},
\]
and \(i_Q\ge L^{1/4}-1\), which gives the first claim with \(\gamma_o=-\log(1-\delta)\) and \(C_o\) large enough to cover small \(L\). For \eqref{eq:sm-stretched}, change \(\tau\) into \(\tau'\) one site of \(\dout\Lambda_L\) at a time; only these sites enter \eqref{eq:mu}, there are \(4(2L+1)\le8(L+1)\) of them, and each change is controlled by the first claim on a set containing \(Q_{\tau,\tau'}\) \cite[(2.1)]{mos}. The last sentence holds because the restriction of the specification to such a square and its outer boundary is that of \(\Z^2\).
\end{proof}

\section{Dynamics}\label{sec:dynamics}

In this section \eqref{eq:bd} holds; by Section~\ref{sec:spatial} and Theorem~\ref{thm:decay}, this is the case under the hypothesis of Theorem~\ref{thm:main} and under that of Theorem~\ref{thm:field}. \(\Lambda\) is a square \(\{1,\dots,L\}^2\) with boundary worldlines \(\tau\), or a torus \(\T_L\). Constants depend only on \((\beta,J,h,\lambda)\) and the constants in \eqref{eq:bd} unless stated otherwise.

\subsection{Finite speed and a recursion}

\begin{lemma}[Finite speed]\label{lem:speed}
For the coupled dynamics started from an ordered pair \((\xi,\xi')\) with \(\xi=\xi'\) on \(B_k(x)=\{z:\|z-x\|_1\le k\}\),
\[
 \PP(\sigma_t(x)\ne\sigma'_t(x))\le\sum_{m>k}\frac{(4t)^m}{m!},
\]
which is at most \(2^{-k}\) when \(k+1\ge8et\).
\end{lemma}

\begin{proof}
Let \(D_s\) be the set of sites where the two copies differ at time \(s\). By (P3) a site can enter \(D\) only at one of its own rings, while one of its neighbours is in \(D\). If \(x\in D_t\), tracing back the last entry times gives a nearest-neighbour sequence \(z_0,z_1,\dots,z_m=x\) with \(z_0\in D_0\), hence \(m>k\), and ring times \(t_1<\dots<t_m\le t\) of \(z_1,\dots,z_m\). For a fixed sequence of sites, the expected number of increasing \(m\)-tuples of ring times in \([0,t]\) is \(t^m/m!\), by the factorial moment formula for independent rate-one Poisson processes, and there are at most \(4^m\) sequences of length \(m\) ending at \(x\). Finally \((4t)^m/m!\le(4et/m)^m\le2^{-m}\) for \(m\ge8et\).
\end{proof}

\begin{lemma}[Recursion]\label{lem:recursion}
Let \(R\colon[1,\infty)\to[0,1]\) satisfy \(R(2t)\le Kt^2R(t)^2+e^{-t}\) for all \(t\ge1\), with \(K\ge1\). Let \(t_0\ge1\) be such that \(16Ks^2e^{-s}\le e^{-s/2}/4\) for all \(s\ge t_0\) and \(4Ks^2R(s)\le e^{-1/2}/2\) for all \(s\in[t_0,2t_0)\). Then \(R(t)\le e^{-mt}\) for all \(t\ge t_0\), with \(m=\min(1/4,1/(4t_0))\).
\end{lemma}

\begin{proof}
Put \(g(s)=4Ks^2R(s)\). Then \(g(2s)=16Ks^2R(2s)\le g(s)^2+16Ks^2e^{-s}\). We claim \(g(s)\le e^{-ms}/2\) for \(s\ge t_0\). On \([t_0,2t_0)\) this is the hypothesis, since \(ms\le1/2\) there. If it holds at \(s\ge t_0\), then \(g(2s)\le e^{-2ms}/4+e^{-s/2}/4\le e^{-2ms}/2\), since \(2m\le1/2\). Every \(t\ge t_0\) is \(2^js\) with \(s\in[t_0,2t_0)\), which proves the claim, and \(R(t)=g(t)/(4Kt^2)\le e^{-mt}\).
\end{proof}

Lemma~\ref{lem:recursion} plays the role of \cite[Lemma~2.4]{holley} in \cite{mo1}, and Lemma~\ref{lem:speed} that of \cite[Lemma~1.1]{sz}.

\subsection{A uniform spectral gap}

\begin{proposition}[Uniform gap, after Martinelli and Olivieri]\label{prop:gap}
There is \(m_o>0\) such that \(\gap(\Lambda,\tau)\ge m_o\) for every square \(\Lambda\) of any side, all boundary worldlines \(\tau\), and every torus.
\end{proposition}

\begin{proof}
We follow the proof of \cite[Theorem~4.1]{mo1} for the block dynamics and indicate the points where the finite-spin and \(\pm1\) assumptions of \cite[Section~4]{mo1}, or its restriction to special sets, require a change. All distances in this proof are \(\ell^\infty\) distances, the norm in which Proposition~\ref{prop:mos} is stated; Martinelli and Olivieri do not fix a norm, and their arguments do not depend on the choice.

\emph{Input.} Fix \(L_o\) larger than the threshold \(\bar L\) of \cite[Theorem~4.1]{mo1} and so large that \(8(L_o+1)C_oe^{-\gamma_oL_o^{1/4}}\le L_o^{-4}\). By \eqref{eq:sm-stretched}, for every square \(Q\) of side \(2L_o+1\) and all boundary worldlines \(\sigma,\sigma'\) of \(Q\),
\begin{equation}\label{eq:mo1-input}
 \TV{\mu^\sigma_{Q,\tilde Q}-\mu^{\sigma'}_{Q,\tilde Q}}\le L_o^{-4},\qquad\tilde Q=\{x\in Q:\dist(x,V)>L_o^{1/2}\},\ V=\{z\notin Q:\sigma_z\ne\sigma'_z\},
\end{equation}
which is the input \cite[(4.2)]{mo1} in dimension two. Squares of side less than \(2L_o+1\) and tori of side less than \(2L_o+3\) are handled by Lemma~\ref{lem:blockgap}, so assume \(\Lambda\) is larger.

\emph{Covering.} For a square of side \(L\ge2L_o+1\), translated to \(\{0,\dots,L-1\}^2\), use the squares of side \(2L_o+1\), called cubes as in \cite{mo1}, whose lower-left corners have both coordinates in \((\{0,L_o,2L_o,\dots\}\cap[0,L-2L_o-1])\cup\{L-2L_o-1\}\); for a torus of side \(L\ge2L_o+3\), use the corners in \(L_o\Z\cap[0,L)\), wrapped around. In each coordinate the intervals \([a+L_o/2,a+3L_o/2]\) for consecutive corners \(a\) cover everything, and the first and last cubes of a square reach its boundary. Hence every \(x\in\Lambda\) lies in a cube \(Q_i\) with \(\dist(x,\dout Q_i\setminus\dout\Lambda)\ge L_o/2\). Each site lies in at most \(16\) cubes and each cube meets at most \(35\) others. The proof of \cite[Theorem~4.1]{mo1} uses only these properties of its covering: the side \(2L_o+1\), the good cube around each site, the bounded number of neighbouring cubes and bounded overlap. In particular it does not use that overlapping cubes are \(L_o\)-translates of each other, which fails for the last cube above. This covers the extension to such sets remarked in \cite{mo1} before their Theorem~4.1.

\emph{Block dynamics and coupling.} Each cube \(Q_i\) carries a rate-one clock, and at its rings the configuration in \(Q_i\) is resampled from \(\mu^\sigma_{Q_i}\). The generator \(\mathcal L_Q=\sum_i(\mu_{Q_i}-I)\) is reversible with Dirichlet form \(\mathcal E_Q(f)=\sum_i\mu[\Var_{\mu^\sigma_{Q_i}}f]\). Two copies \((\sigma,\sigma')\) are updated together by the coupling of Lemma~\ref{lem:maxcoupling} for \(\mu^\sigma_{Q_i}\), \(\mu^{\sigma'}_{Q_i}\) with \(B=\tilde Q_i\), defined as in \eqref{eq:mo1-input}. It attains the minimum in \cite[(4.7)]{mo1}, it is the identity coupling when the boundary worldlines of \(Q_i\) agree, and it is a measurable kernel because \(V\) takes finitely many values and depends measurably on \((\sigma,\sigma')\). Let \(\rho_Q(t)=\sup_{\sigma,\sigma'}\sup_x\PP(\sigma_t(x)\ne\sigma'_t(x))\) for this coupled block dynamics \cite[(4.8)]{mo1}.

\emph{Recursion.} Since the block coupling is the identity on cubes whose boundary worldlines agree, disagreements move by at most \(2L_o+2\) per ring, and the proof of Lemma~\ref{lem:speed} shows that a disagreement at \(x\) at time \(t\) that is absent from the ball of radius \(C(2L_o+2)t\) around \(x\) at time \(0\) has probability at most \(e^{-t}\), for a numerical constant \(C\). The Markov property at time \(t\) then gives \(\rho_Q(2t)\le Kt^2\rho_Q(t)^2+e^{-t}\) for \(t\ge1\), with \(K=(2C(2L_o+2)+1)^2\), which is \cite[(4.9)--(4.11)]{mo1}.

\emph{Seed on an interval.} Lemma~\ref{lem:recursion} needs a seed on a whole interval \([t_o,2t_o)\), whereas \cite[(4.13)]{mo1} is proved at a single time. Let \(a\) be large, \(t_o=L_o^{1/2}/(40a)\), and for \(s\in[t_o,2t_o)\) let \(N=\lceil as\rceil\le L_o^{1/2}/10\) (for \(L_o\) large). The estimate \cite[(4.13)]{mo1} at time \(s\) applies: the cube around \(x\) is updated at least once, and the cube and its at most \(35\) neighbours are updated at most \(N\) times in total, all updates being good (an update of \(Q_i\) is bad if the copies differ somewhere on \(\tilde Q_i\) afterwards), except on an event of probability at most \(2e^{-s}+NL_o^{-4}\), by \eqref{eq:mo1-input} and a Poisson tail bound for the \(36\) clocks; off this event \(\sigma_s(x)=\sigma'_s(x)\) by the propagation argument of \cite{mo1}. Hence \(4Ks^2\rho_Q(s)\le4K(2t_o)^2(2e^{-t_o}+(2at_o+1)L_o^{-4})\), which is of order \(L_o^{-1/2}\), uniformly on the interval. For \(L_o\) large it is at most \(e^{-1/2}/2\), and \(16Ks^2e^{-s}\le e^{-s/2}/4\) holds for \(s\ge t_o\), because \(\log K=O(\log L_o)\). Lemma~\ref{lem:recursion} gives \(\rho_Q(t)\le e^{-m_Qt}\) for \(t\ge t_o\), with \(m_Q=1/(4t_o)\), uniformly in \(\Lambda\) and \(\tau\).

\emph{From \(\rho_Q\) to the block gap.} This is the step that Martinelli and Olivieri call elementary for finite spaces \cite{mo1}. Let \(f\) be bounded and \(T_t=e^{t\mathcal L_Q}\). Then \(|T_tf(\sigma)-T_tf(\sigma')|\le2\|f\|_\infty\PP(\sigma_t\ne\sigma'_t)\le2\|f\|_\infty|\Lambda|\rho_Q(t)\), so \(\Var_\mu(T_tf)\le\|f\|_\infty^2|\Lambda|^2e^{-2m_Qt}\). If \(E_f\) is the spectral measure of \(f-\mu f\) for the bounded self-adjoint operator \(-\mathcal L_Q\), then \(e^{-2\kappa t}E_f([0,\kappa])\le\Var_\mu(T_tf)\) for every \(t\), so \(E_f([0,\kappa])=0\) for \(\kappa<m_Q\). Bounded functions are dense in \(L^2(\mu)\), so \(\gap(\mathcal L_Q)\ge m_Q\).

\emph{From block gap to single-site gap.} This replaces \cite[(4.5)]{mo1}. Apply Lemma~\ref{lem:blockgap} to each \(\mu^\sigma_{Q_i}\) and use \(\mu[\mu^\sigma_{Q_i}[k]]=\mu[k]\) (DLR):
\[
 \Var_\mu f\le\frac{\mathcal E_Q(f)}{m_Q}\le\frac{e^{2w_{Q}+w_1}}{m_Q}\sum_i\sum_{x\in Q_i}\mu[\Var_{\mu_x}f]\le\frac{16\,e^{2w_{Q}+w_1}}{m_Q}\,\mathcal E(f),
\]
where \(w_Q=(8J+2|\lambda|)\beta(2L_o+1)^2\) and \(w_1\) is as in Lemma~\ref{lem:blockgap}.
Take \(m_o\) to be the smaller of this bound and the bound of Lemma~\ref{lem:blockgap} for the small volumes.
\end{proof}

\subsection{Stretched-exponential decay of the monotone discrepancy}

For \(x\in\Lambda\) let \(g_x(\sigma)=\sigma_x\bullet\one\), a bounded increasing function, and
\[
 \rho(t)=\sup_{\Lambda,\tau,x}\bigl[P_tg_x(+)-P_tg_x(-)\bigr],
\]
where \(\pm\) are the constant configurations and the supremum runs over squares with boundary worldlines and tori.

\begin{proposition}\label{prop:stretched}
There are \(C_3,c_3>0\) such that \(\rho(t)\le C_3e^{-c_3t^{1/8}}\) for all \(t\ge0\).
\end{proposition}

\begin{proof}
We adapt \cite[Theorem~4.2, (4.16)--(4.20)]{mo1}. Fix \(\Lambda,\tau,x\) and an integer \(R\ge1\).

\emph{Localization.} For a square \(\Lambda=\{1,\dots,L\}^2\) let \(s=\min(L,2R+1)\) and let \(\Lambda_R(x)\subset\Lambda\) be the \(s\times s\) square whose projection to each coordinate is \([a,a+s-1]\) with \(a=\min(\max(x_i-R,1),L-s+1)\). Every site of \(\Lambda\setminus\Lambda_R(x)\) adjacent to \(\Lambda_R(x)\) is at distance at least \(R+1\) from \(x\), and such sites exist only if \(s=2R+1\). For a torus with \(L\le2R+2\) let \(\Lambda_R(x)=\T_L\); otherwise let it be the square of side \(2R+1\) centred at \(x\). Let \(\mu^{R,\pm}\) be the measure on \(\Lambda_R(x)\) with boundary worldlines \(\pm\) on \(\Lambda\setminus\Lambda_R(x)\) and \(\tau\) outside \(\Lambda\), and \(E^{R,\pm}_\pm\) the corresponding dynamics started from \(\pm\). The censored dynamics that updates only \(\Lambda_R(x)\) and starts from \(+\) is the dynamics of \(\mu^{R,+}\) started from \(+\). By Lemma~\ref{lem:mw}(d),
\[
 P_tg_x(+)-P_tg_x(-)\le\bigl[E^{R,+}_+g_x(\sigma_t)-\mu^{R,+}(g_x)\bigr]+\bigl[\mu^{R,+}(g_x)-\mu^{R,-}(g_x)\bigr]+\bigl[\mu^{R,-}(g_x)-E^{R,-}_-g_x(\sigma_t)\bigr].
\]
This replaces the use of attractivity in \cite[(4.16)]{mo1}.

\emph{Relaxation from the constant path.} The constant configuration \(+\) is an atom of \(\mu^{R,+}\), so \(\delta_+\) has density \(h_0=\one_{\{+\}}/\mu^{R,+}(+)\), and \(E^{R,+}_+g_x(\sigma_t)-\mu^{R,+}(g_x)=\langle h_0-1,P_t(g_x-\mu^{R,+}g_x)\rangle_{\mu^{R,+}}\). By Proposition~\ref{prop:gap}, since \(\Lambda_R(x)\) is a square or a torus, and Lemma~\ref{lem:atom}, its absolute value is at most \(\mu^{R,+}(+)^{-1/2}\beta e^{-m_ot}\le\beta e^{A_0(2R+2)^2/2-m_ot}\). The third term is bounded in the same way. This adapts \cite[(4.19)--(4.20)]{mo1}, where the same factor \(\mu(+)^{-1}\) appears; here \(+\) is an atom of a measure on a continuum.

\emph{Boundary term.} If \(\Lambda_R(x)\) has no neighbour in \(\Lambda\setminus\Lambda_R(x)\), the middle term vanishes. Otherwise \(\Lambda_R(x)\) is a square of radius \(R\), and the two boundary conditions differ at most at its \(4(2R+1)\) outer neighbours in \(\Lambda\), each at distance at least \(R+1\ge R^{1/2}\) from \(x\). Changing them one at a time and applying the first claim of Proposition~\ref{prop:mos} to the marginal at \(x\) gives a middle term at most \(2\beta\cdot8(R+1)C_oe^{-\gamma_oR^{1/4}}\). This uses strong mixing on squares directly, in place of \cite[Proposition~4.1]{mo1}, which is taken from \cite[Lemma~3.1]{sz} for finite spin spaces.

\emph{Choice of scale.} Take \(R=\lfloor c_0t^{1/2}\rfloor\) with \(c_0\) small enough that \(A_0(2c_0t^{1/2}+2)^2/2\le m_ot/2\) for \(t\ge t_1\). Then \(\rho(t)\le2\beta e^{-m_ot/2}+16\beta(c_0t^{1/2}+1)C_oe^{-\gamma_o(c_0t^{1/2}/2)^{1/4}}\) for \(t\ge t_1\), and \(\rho\le2\beta\) always.
\end{proof}

\subsection{Holley's recursion with Lindvall's coupling}

For \(\Lambda,\tau\) let \(R_{\Lambda,\tau}(t)=\sup_{\xi\le\xi'}\sup_{x\in\Lambda}\PP(\sigma_t(x)\ne\sigma'_t(x))\) for the coupled dynamics of Section~\ref{sec:setting} started from \((\xi,\xi')\), and \(R(t)=\sup_{\Lambda,\tau}R_{\Lambda,\tau}(t)\) over squares with boundary worldlines and tori.

\begin{proposition}\label{prop:holley}
There are \(t_0,m>0\) such that \(R(t)\le e^{-mt}\) for all \(t\ge t_0\).
\end{proposition}

\begin{proof}
\emph{Recursion.} Fix \(\Lambda,\tau\), an ordered pair, \(x\in\Lambda\) and \(t\ge1\). Let \(k=\lceil8et\rceil\) and \(A=B_k(x)\), so \(|A|\le2k^2+2k+1\le Kt^2\) with \(K=1200\). By the Markov property at time \(t\), and since the pair at time \(t\) is ordered (P1),
\[
 \PP(\sigma_{2t}(x)\ne\sigma'_{2t}(x))\le\sum_{z\in A}\E\bigl[\one\{\sigma_t(z)\ne\sigma'_t(z)\}\Phi(\sigma_t,\sigma'_t)\bigr]+\E\bigl[\one\{\sigma_t=\sigma'_t\text{ on }A\}\Phi(\sigma_t,\sigma'_t)\bigr],
\]
where \(\Phi(\zeta,\zeta')\) is the probability that the coupled dynamics started from \((\zeta,\zeta')\) disagrees at \(x\) at time \(t\). For ordered \((\zeta,\zeta')\), \(\Phi\le R_{\Lambda,\tau}(t)\), and on \(\{\sigma_t=\sigma'_t\text{ on }A\}\), \(\Phi\le2^{-k}\le e^{-t}\) by Lemma~\ref{lem:speed}. So \(R_{\Lambda,\tau}(2t)\le Kt^2R_{\Lambda,\tau}(t)^2+e^{-t}\).

\emph{Seed.} This replaces the identity for \(\pm1\) spins in \cite[(4.14)--(4.15)]{mo1}. If \(x\) does not ring in \([t/2,t]\), an event of probability \(e^{-t/2}\), we bound by \(1\). Otherwise let \(u\) be the last ring of \(x\) in \([t/2,t]\); then \(\sigma_t(x)\ne\sigma'_t(x)\) only if the update at \(u\) produced a disagreement. By the Mecke formula for the clock of \(x\), whose points after \(u\) are independent of the past, and by (P2), the probability of this is at most \(\int_{t/2}^te^{-(t-u)}\E\,\TV{\mu_{h_x(\sigma_u)}-\mu_{h_x(\sigma'_u)}}\dd u\). By Lemma~\ref{lem:rn}, the order (P1) and Lemma~\ref{lem:mw}(b),
\[
 \E\,\TV{\mu_{h_x(\sigma_u)}-\mu_{h_x(\sigma'_u)}}\le2J\sum_{z\sim x,\,z\in\Lambda}\E\|\sigma_u(z)-\sigma'_u(z)\|_1=2J\sum_{z}\bigl[P_ug_z(\xi')-P_ug_z(\xi)\bigr]\le8J\rho(u),
\]
because \(-\le\xi\le\xi'\le+\); boundary sites contribute nothing since both copies see the same \(\tau\). Hence \(R(t)\le e^{-t/2}+8J\sup_{u\in[t/2,t]}\rho(u)\le e^{-t/2}+8JC_3e^{-c_3(t/2)^{1/8}}\) by Proposition~\ref{prop:stretched}.

\emph{Conclusion.} Choose \(t_0\ge1\) with \(16Ks^2e^{-s}\le e^{-s/2}/4\) for \(s\ge t_0\) and \(4K(2t_0)^2[e^{-t_0/2}+8JC_3e^{-c_3(t_0/2)^{1/8}}]\le e^{-1/2}/2\). Lemma~\ref{lem:recursion}, applied to each \(R_{\Lambda,\tau}\) with these uniform hypotheses, gives \(R(t)\le e^{-mt}\) for \(t\ge t_0\).
\end{proof}

\subsection{Proofs of the main results}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:field}]
Under either hypothesis \eqref{eq:bd} holds (Proposition~\ref{prop:box}, respectively Theorem~\ref{thm:decay}), so the results of this section apply.

\emph{Continuous time.} Since \(\mu=\int\mu(\dd\eta)P_t(\eta,\cdot)\), for every \(\xi\)
\[
 \TV{P_t(\xi,\cdot)-\mu}\le\TV{P_t(\xi,\cdot)-P_t(+,\cdot)}+\int\mu(\dd\eta)\TV{P_t(+,\cdot)-P_t(\eta,\cdot)}\le2\sup_\zeta\PP(\sigma^\zeta_t\ne\sigma^+_t),
\]
where \((\sigma^\zeta,\sigma^+)\) is the coupled dynamics started from the ordered pair \((\zeta,+)\). A union bound over the \(n\) sites and Proposition~\ref{prop:holley} give \(\PP(\sigma^\zeta_t\ne\sigma^+_t)\le nR(t)\le ne^{-mt}\) for \(t\ge t_0\), which is \eqref{eq:main-cont}.

\emph{Discrete time.} Run the coupled dynamics in discrete time, updating one uniformly chosen site per step; the continuous-time coupled dynamics is this chain run at the jump times of a Poisson process \(N(t)\) of rate \(n\), independent of it. Fix \(\zeta\) and let \(d_k=\TV{P^k(\zeta,\cdot)-P^k(+,\cdot)}\) and \(D_k\) the probability that the discrete coupled chain from \((\zeta,+)\) disagrees after \(k\) steps. Then \(d_k\le D_k\), \(k\mapsto d_k\) is non-increasing because Markov kernels contract total variation, and \(\E D_{N(t)}=\PP(\sigma^\zeta_t\ne\sigma^+_t)\le ne^{-mt}\) for \(t\ge t_0\). By Markov's inequality \(\PP(N(t)\le k)\ge1/2\) for \(k\ge2nt\), and on this event \(d_k\le d_{N(t)}\le D_{N(t)}\). Hence \(d_k\le2\E D_{N(t)}\le2ne^{-mt}\) and \(\sup_\xi\TV{P^k(\xi,\cdot)-\mu}\le2\sup_\zeta d_k\le4ne^{-mt}\). With \(t=t_0+m^{-1}\log(4n/\varepsilon)\) this is at most \(\varepsilon\), which proves \eqref{eq:main-disc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:byproducts}]
Part (a) is Proposition~\ref{prop:wm} and part (b) is Proposition~\ref{prop:gap}. For (c), let \(\tau''\) agree with \(\tau\) off \(y\) and have \(\tau''_y\equiv+\). Then \(\tau\le\tau''\), \(\tau'\le\tau''\), and each pair differs only at \(y\), so by the triangle inequality it suffices to treat \(\tau\le\tau''\). Run the coupled dynamics with boundary worldlines \(\tau\) and \(\tau''\) from the common initial configuration \(+\); the local fields remain ordered, so Lemma~\ref{lem:lindvall} applies at every update. A disagreement can be created only at an update of a neighbour of \(y\), so the argument of Lemma~\ref{lem:speed} gives \(\PP(\sigma_t(x)\ne\sigma''_t(x))\le\sum_{j\ge\|x-y\|_1}(4t)^j/j!\). Moreover \(\TV{(\delta_+P^\tau_t)_\Delta-\mu^\tau_{\Lambda,\Delta}}\le\int\mu^\tau_\Lambda(\dd\eta)\,\PP(\sigma^+_t\ne\sigma^\eta_t\text{ on }\Delta)\le|\Delta|R(t)\), and likewise for \(\tau''\). With \(\ell=\dist_1(\Delta,y)\ge\dist(\Delta,y)\) and \(t=\ell/(8e)\), Proposition~\ref{prop:holley} gives
\[
 \TV{\mu^\tau_{\Lambda,\Delta}-\mu^{\tau''}_{\Lambda,\Delta}}\le2|\Delta|e^{-m\ell/(8e)}+|\Delta|\sum_{j\ge\ell}2^{-j}
\]
when \(t\ge t_0\); for \(\ell<8et_0\) the bound \(2\) is absorbed into the constant.
\end{proof}

\section{Finite-volume decay in a longitudinal field}\label{sec:field}

In this section we prove Theorem~\ref{thm:decay}. The global spin flip \(\sigma\mapsto-\sigma\) maps \(\mu^\pm_\Lambda\) at field \(\lambda\) to \(\mu^\mp_\Lambda\) at field \(-\lambda\), and leaves the difference in Theorem~\ref{thm:decay} unchanged, so we assume \(\lambda>0\). Fix \(N\ge1\) and let \(\Lambda=Q_N\), \(S=\R/\beta\Z\) (identified with \([0,\beta)\)), \(K=\Lambda\times S\), and \(k_x=|\{z\notin\Lambda:z\sim x\}|\), so that \(\sum_xk_x=4(2N+1)\). We write \(\langle\cdot\rangle^0_\Lambda\) for the measure \eqref{eq:mu} without the boundary term (free boundary condition), \(\sigma_u=\sigma_x(t)\) for \(u=(x,t)\in K\), and \(o=(0,s_0)\) for a fixed point. The lower bound in Theorem~\ref{thm:decay} is Lemma~\ref{lem:mw}(c). For the upper bound we follow Ott's three steps \cite[Section~6]{ott}:
\[
 \mu^+_\Lambda(\sigma_o)-\mu^-_\Lambda(\sigma_o)=\bigl[\mu^+_\Lambda(\sigma_o)-\langle\sigma_o\rangle^0_\Lambda\bigr]+\bigl[\langle\sigma_o\rangle^0_\Lambda-\mu^-_\Lambda(\sigma_o)\bigr].
\]

\subsection{Plus versus free}

For \(g\colon\Lambda\to\R\) let \(\nu_g\) be the measure on \(\Sigma^\Lambda\) with density proportional to \(\exp\bigl(J\sum_{\{x,y\}\subset\Lambda,x\sim y}\sigma_x\bullet\sigma_y+\sum_xg_x\,\sigma_x\bullet\one\bigr)\) with respect to \(\varphi^{\otimes\Lambda}\); so \(\nu_g=\langle\cdot\rangle^0_\Lambda\) for \(g\equiv\lambda\). Let \(|t-t'|_S\) be the distance on the circle.

\begin{proposition}[Crawford--Ioffe bound on boxes]\label{prop:ci}
There are \(c_1,c_2>0\), depending only on \((\beta,J,h,\lambda)\), such that for every \(N\ge1\), every \(g\colon Q_N\to[\lambda,\infty)\) and all \(u=(x,t)\), \(v=(y,t')\) in \(K\),
\[
 0\le\Cov_{\nu_g}(\sigma_u,\sigma_v)\le c_2\,e^{-c_1(\|x-y\|_1+|t-t'|_S)}.
\]
\end{proposition}

On tori with a constant field this is \cite[Lemma~5.1]{ci}, stated there for imaginary-time correlations of the quantum model and uniformly in the volume and in \(\beta\). Appendix~\ref{app:ci} derives the representation on which their proof rests for boxes with site-dependent fields, identifies their correlations with path covariances, and checks the remaining steps.

\begin{lemma}[Plus versus free]\label{lem:plusfree}
For every \(N\ge1\) and \(s_0\in[0,\beta)\), \(0\le\mu^+_{Q_N}(\sigma_o)-\langle\sigma_o\rangle^0_{Q_N}\le4(2N+1)J\beta c_2e^{-c_1N}\).
\end{lemma}

\begin{proof}
This is Ott's interpolation \cite[Lemma~6.2]{ott}. For \(s\in[0,1]\) let \(g^s_x=\lambda+sJk_x\). Then \(\nu_{g^0}=\langle\cdot\rangle^0_\Lambda\), and \(\nu_{g^1}=\mu^+_\Lambda\) because the plus boundary worldlines contribute \(Jk_x\,\sigma_x\bullet\one\). Differentiating under the integral sign, which is allowed since the exponent is bounded,
\[
 \frac{\dd}{\dd s}\nu_{g^s}(\sigma_o)=J\sum_{x\in\din\Lambda}k_x\int_0^\beta\Cov_{\nu_{g^s}}(\sigma_o,\sigma_x(t))\dd t.
\]
Since \(g^s\ge\lambda\), Proposition~\ref{prop:ci} bounds this by \(J\beta c_2\sum_xk_xe^{-c_1\|x\|_1}\le4(2N+1)J\beta c_2e^{-c_1N}\), because \(\|x\|_1\ge\|x\|=N\) on \(\din\Lambda\), and shows that it is nonnegative. Integrate over \(s\in[0,1]\).
\end{proof}

For a general finite \(\Lambda\ni0\) the same argument, with \(k_x\le4\) and Proposition~\ref{prop:ci} on \(\Lambda\) (whose proof in Appendix~\ref{app:ci} does not use that \(\Lambda\) is a square), gives the bound \(4J\beta c_2|\din\Lambda|e^{-c_1(d-1)}\) with \(d=\dist_\infty(0,\Z^2\setminus\Lambda)\); we only need squares.

\subsection{The space--time random-cluster representation with a field}

\paragraph{Configurations.} Let \(E_\Lambda\) be the set of nearest-neighbour edges of \(\Lambda\), and let \(E_\partial\) consist of \(k_x\) distinct edges between \(x\) and an extra vertex \(\partial\), for each \(x\in\din\Lambda\). Deaths are points of \(X_D=K\), bridges are points of \(X_B=(E_\Lambda\cup E_\partial)\times S\), and \(X=X_D\sqcup X_B\). Let \(\varrho\) be the measure on \(X\) equal to \(h\) times Lebesgue measure on \(X_D\) and \(2J\) times Lebesgue measure on each \(e\times S\), and let \(\Pi\) be the law of the Poisson process on \(X\) with intensity \(\varrho\). A configuration \(\omega=(D,B)\) is a finite subset of \(X\); we consider only configurations whose time coordinates are pairwise distinct, which holds \(\Pi\)-almost surely.

The \emph{arcs} of \(\omega\) at a site \(x\) are the connected components of \(\{x\}\times(S\setminus D_x)\), where \(D_x\) is the set of death times at \(x\); if \(D_x=\emptyset\) the only arc is the full circle. Let \(G(\omega)\) be the multigraph whose vertices are the arcs and \(\partial\), in which a bridge \((xy,t)\) joins the arcs containing \((x,t)\) and \((y,t)\), and a bridge \((x\partial,t)\) joins the arc containing \((x,t)\) to \(\partial\). Clusters are the connected components of \(G(\omega)\). We identify a cluster \(\mathcal C\) with the union of its arcs, a subset of \(K\), and write \(|\mathcal C|\) for its Lebesgue measure; \(\mathcal C_\partial\) is the cluster of \(\partial\), and \(\mathcal C_u\) the cluster of \(u\in K\setminus D\). We write \(\partial\leftrightarrow A\) if \(\mathcal C_\partial\) meets \(A\subset K\). Put
\[
 f(\omega)=\prod_{\mathcal C}2\cosh(\lambda|\mathcal C|),\qquad \mathsf P(\dd\omega)=\frac{f(\omega)\,\Pi(\dd\omega)}{\Pi(f)},
\]
the product running over all clusters, \(\mathcal C_\partial\) included. Since there are at most \(1+|\Lambda|+|D|\) clusters, \(f\le e^{\lambda\beta|\Lambda|}2^{1+|\Lambda|+|D|}\), which is \(\Pi\)-integrable. This is the continuum version of the random-cluster measure with a field used by Ott \cite[Section~6]{ott}.

\paragraph{Domains.} A \emph{domain} is a set \(W\subset K\) whose fibre \(W_x\subset S\) at each site is either \(S\) or a finite union of disjoint open arcs. The free random-cluster measure with a field on \(W\) is defined in the same way, with deaths in \(W\), bridges in \(X_B(W)=\{(xy,t)\in E_\Lambda\times S:(x,t),(y,t)\in W\}\) and no edges to \(\partial\), and arcs the components of \(W_x\setminus D_x\): it is \(\mathsf P_W=f_W\Pi_W/\Pi_W(f_W)\), where \(\Pi_W\) is the Poisson process with intensity \(\varrho\) restricted to \(W\sqcup X_B(W)\) and \(f_W\) is the product of \(2\cosh(\lambda|\mathcal C|)\) over its clusters. The \emph{free space--time Ising measure} \(\langle\cdot\rangle^{\mathrm f}_W\) on \(W\) has density proportional to \(\exp\bigl(J\sum_{xy\in E_\Lambda}\int_{W_x\cap W_y}\sigma_x\sigma_y\dd t+\lambda\sum_x\int_{W_x}\sigma_x\dd t\bigr)\) with respect to the product of the a priori laws of the fibres: \(\varphi\) on a full circle, and on each arc of a fibre a uniform initial sign and flips at the points of a Poisson process of intensity \(h\). This is the space--time Ising model of \cite[Section~2.2]{bg} on the region \(W\) in the sense of \cite[Section~2.1.1]{bj}, with coupling \(J\), death rate \(h\), field \(\lambda\), and the boundary condition that is free at the endpoints of the arcs of \(W\) and wires the two ends \(0\) and \(\beta\) of each fibre that passes through \(0\equiv\beta\) (the periodic identification); for \(W=K\) it is \(\langle\cdot\rangle^0_\Lambda\).

\paragraph{Measurability.} On the configurations with \(m\) points, the combinatorial type (which points are deaths and at which sites, which are bridges and on which edges, and the linear order in \([0,\beta)\) of the time coordinates at each site and at neighbouring sites, which also fixes the start-time order of arcs used below) is constant on each of finitely many Borel cells defined by strict inequalities between coordinates. On each cell \(G(\omega)\) is fixed and the endpoints of the arcs of every cluster are coordinates of \(\omega\). Hence all quantities below (\(\mathcal C_\partial\), \(|\mathcal C|\), connection events, and the vertex cut chosen in the proof of Proposition~\ref{prop:boundary}) are Borel functions of \(\omega\).

\begin{lemma}[Edwards--Sokal coupling]\label{lem:es}
Given \(\omega\), give each cluster \(\mathcal C\) the sign \(s_{\mathcal C}=+1\) with probability \(e^{\lambda|\mathcal C|}/(2\cosh\lambda|\mathcal C|)\) and \(-1\) otherwise, independently, and let \(\sigma_u=s_{\mathcal C_u}\) for \(u\in K\setminus D\) (each \(\sigma_x\) extended to a c\`adl\`ag path) and \(\sigma_\partial=s_{\mathcal C_\partial}\).
\begin{enumerate}
\item[(i)] The law of \(\sigma\) given \(\sigma_\partial=-1\) is \(\mu^-_\Lambda\), and \(\PP(\sigma_\partial=-1\mid\omega)=p(\omega):=(e^{2\lambda|\mathcal C_\partial|}+1)^{-1}\). Consequently, for \(u\in K\),
\begin{equation}\label{eq:minus-rep}
 \mu^-_\Lambda(\sigma_u)\,\mathsf E[p]=\mathsf E\bigl[p\,\bigl(\one\{u\notin\mathcal C_\partial\}\tanh(\lambda|\mathcal C_u|)-\one\{u\in\mathcal C_\partial\}\bigr)\bigr].
\end{equation}
\item[(ii)] The same construction on a domain \(W\) gives \(\langle\cdot\rangle^{\mathrm f}_W\); in particular \(\langle\sigma_u\rangle^{\mathrm f}_W=\mathsf E_W[\tanh(\lambda|\mathcal C_u|)]\ge0\) for \(u\in W\).
\end{enumerate}
\end{lemma}

This is the space--time analogue of \cite[(14)]{ott}; the proof is in Appendix~\ref{app:rc}. Define
\[
 \mathsf P^-(A)=\frac{\mathsf E[p\,\one_A]}{\mathsf E[p]},\qquad \mathsf P_{\mathrm{fr}}(A)=\frac{\mathsf E[e^{-2\lambda|\mathcal C_\partial|}\one_A]}{Z_{\mathrm{fr}}},\qquad Z_{\mathrm{fr}}=\mathsf E[e^{-2\lambda|\mathcal C_\partial|}].
\]
Since \(e^{-2\lambda|\mathcal C_\partial|}/2\le p\le e^{-2\lambda|\mathcal C_\partial|}\), we have \(\mathsf P^-(A)\le2\mathsf P_{\mathrm{fr}}(A)\) for every event \(A\), as observed by Ott in the proof of \cite[Claim~6.4]{ott}.

\begin{lemma}[Local bounds]\label{lem:local}
Let \(c(\xi;\omega)=f(\omega\cup\{\xi\})/f(\omega)\) for \(\xi\in X\).
\begin{enumerate}
\item[(a)] For \(m\ge1\) and measurable \(F\ge0\) on \(X^m\times\{\text{configurations}\}\), writing \(\xi=(\xi_1,\dots,\xi_m)\), \(\bar\xi=\{\xi_1,\dots,\xi_m\}\) and \(\bar\xi_{<i}=\{\xi_1,\dots,\xi_{i-1}\}\),
\[
 \mathsf E\Bigl[\sum_{\xi}F(\xi,\omega\setminus\bar\xi)\Bigr]=\int\mathsf E\Bigl[F(\xi,\omega)\prod_{i=1}^mc(\xi_i;\omega\cup\bar\xi_{<i})\Bigr]\varrho^m(\dd\xi),
\]
the sum running over ordered \(m\)-tuples of distinct points of \(\omega\).
\item[(b)] \(c(\xi;\omega)\in[1/2,1]\) if \(\xi\) is a bridge and \(c(\xi;\omega)\in[1,2]\) if \(\xi\) is a death.
\item[(c)] For disjoint Borel sets \(b_1,\dots,b_m\subset K\), \(\mathsf P(D(b_i)\ge1\ \forall i)\le\prod_i2h|b_i|\); and \(\mathsf E[D(K)(D(K)-1)\cdots(D(K)-m+1)]\le(2h\beta|\Lambda|)^m\).
\item[(d)] For every Borel \(R\subset X_B\), \(\mathsf P(B\cap R=\emptyset)\ge e^{-\varrho(R)}\).
\end{enumerate}
\end{lemma}

Part (a) is the Georgii--Nguyen--Zessin formula for \(\mathsf P\); we derive it from the Mecke equation in Appendix~\ref{app:rc}, together with (b)--(d).

\paragraph{The spatial Markov property.} For a configuration \(\omega\) let \(\bar{\mathcal C}_\partial(\omega)\) be the closure of \(\mathcal C_\partial(\omega)\) in \(K\), and let
\[
 \omega_{\mathrm{in}}=\bigl(D\cap\bar{\mathcal C}_\partial(\omega)\bigr)\cup\{\text{bridges of }\omega\text{ on }E_\partial\text{ or with an endpoint in }\mathcal C_\partial(\omega)\},\qquad\omega_{\mathrm{out}}=\omega\setminus\omega_{\mathrm{in}},
\]
the deaths that bound the arcs of \(\mathcal C_\partial\) and the bridges that build it. For a configuration \(\eta\) let \(W(\eta)=K\setminus\bar{\mathcal C}_\partial(\eta)\), a domain.

\begin{proposition}[Spatial Markov property]\label{prop:markov}
\(\mathcal C_\partial(\omega_{\mathrm{in}})=\mathcal C_\partial(\omega)\), and for every \(u\in K\setminus(\bar{\mathcal C}_\partial(\omega)\cup D)\) the cluster \(\mathcal C_u(\omega)\) is the cluster of \(u\) in the configuration \(\omega_{\mathrm{out}}\) of the domain \(W(\omega_{\mathrm{in}})\). Moreover, for every measurable \(H\ge0\),
\[
 \mathsf E\bigl[H(\omega_{\mathrm{in}},\omega_{\mathrm{out}})\bigr]=\mathsf E\bigl[\bar H(\omega_{\mathrm{in}})\bigr],\qquad \bar H(\eta)=\mathsf E_{W(\eta)}[H(\eta,\cdot)],
\]
where \(\mathsf E_W\) is the expectation under \(\mathsf P_W\), and \(\eta\mapsto\bar H(\eta)\) is measurable.
\end{proposition}

In words, given the boundary cluster, the rest of the configuration is the free random-cluster measure with a field on the complementary domain. For the discrete model this is the decoupling property of closed edges \cite[Section~6]{ott}. In continuous time \(\mathcal C_\partial\) is a random closed set; we obtain the statement as an exact disintegration from the multivariate Mecke equation for Poisson processes \cite[Theorem~4.4]{lp}, without discretizing time (Appendix~\ref{app:rc}).

\subsection{Free versus minus}

\begin{lemma}[Free versus minus]\label{lem:freeminus}
For \(N\) divisible by \(4\) and every \(s_0\),
\[
 0\le\langle\sigma_o\rangle^0_{Q_N}-\mu^-_{Q_N}(\sigma_o)\le\bigl[\mu^+_{Q_{N/4}}(\sigma_o)-\langle\sigma_o\rangle^0_{Q_{N/4}}\bigr]+2\,\mathsf P^-(\partial\leftrightarrow Q_{N/4}\times S).
\]
\end{lemma}

\begin{proof}
We follow Ott's proof of \cite[Lemma~6.3]{ott}. The lower bound is monotonicity in the field, Lemma~\ref{lem:mw}(a) \cite[Theorem~3.2]{mw}: \(\mu^-_{Q_N}=\nu_g\) with \(g_x=\lambda-Jk_x\le\lambda\), while \(\langle\cdot\rangle^0_{Q_N}=\nu_\lambda\). (The lower bound is not used in Theorem~\ref{thm:decay}.) Let \(A=\{\partial\leftrightarrow Q_{N/4}\times S\}\), so \(\{o\in\mathcal C_\partial\}\subset A\). By \eqref{eq:minus-rep} and \(\tanh\ge0\),
\[
 \mu^-_\Lambda(\sigma_o)\,\mathsf E[p]\ge\mathsf E\bigl[p\,\one_{A^c}\tanh(\lambda|\mathcal C_o|)\bigr]-\mathsf E[p\,\one_A].
\]
The factor \(p\,\one_{A^c}\) is a function of \(\mathcal C_\partial=\mathcal C_\partial(\omega_{\mathrm{in}})\), and on \(A^c\) the point \(o\) lies in \(W(\omega_{\mathrm{in}})\) and \(\tanh(\lambda|\mathcal C_o|)\) is the corresponding function of \(\omega_{\mathrm{out}}\) in that domain. By Proposition~\ref{prop:markov} and Lemma~\ref{lem:es}(ii),
\[
 \mathsf E\bigl[p\,\one_{A^c}\tanh(\lambda|\mathcal C_o|)\bigr]=\mathsf E\bigl[p\,\one_{A^c}\,\langle\sigma_o\rangle^{\mathrm f}_{W(\omega_{\mathrm{in}})}\bigr].
\]
On \(A^c\) the domain \(W=W(\omega_{\mathrm{in}})\) contains \(Q_{N/4}\times S\), and \(Q_{N/4}\times S\) is obtained from \(W\) by removing \(W\setminus(Q_{N/4}\times S)\), a finite union of intervals of positive length whose interiors do not contain \(o\). Domain monotonicity \cite[Lemma~4.4, (4.13)]{bg}, proved in \cite[Lemma~2.2.22, (2.2.36)]{bj} for regions with arbitrary boundary conditions, gives \(\langle\sigma_o\rangle^{\mathrm f}_W\ge\langle\sigma_o\rangle^0_{Q_{N/4}}=:m\), and \(0\le m\le1\) by Lemma~\ref{lem:es}(ii). Hence
\[
 \mu^-_\Lambda(\sigma_o)\,\mathsf E[p]\ge m\bigl(\mathsf E[p]-\mathsf E[p\,\one_A]\bigr)-\mathsf E[p\,\one_A]\ge m\,\mathsf E[p]-2\,\mathsf E[p\,\one_A],
\]
that is, \(\mu^-_\Lambda(\sigma_o)\ge\langle\sigma_o\rangle^0_{Q_{N/4}}-2\mathsf P^-(A)\). Finally, by the DLR property the conditional law of the worldlines in \(Q_{N/4}\) under \(\langle\cdot\rangle^0_\Lambda\) is \(\mu^\eta_{Q_{N/4}}\), with \(\eta\) the worldlines in \(\Lambda\setminus Q_{N/4}\), and \(\mu^\eta_{Q_{N/4}}\preccurlyeq\mu^+_{Q_{N/4}}\) by Lemma~\ref{lem:mw}(c); so \(\langle\sigma_o\rangle^0_\Lambda\le\mu^+_{Q_{N/4}}(\sigma_o)\).
\end{proof}

\subsection{The boundary cluster}

The next proposition is the space--time analogue, in two dimensions, of \cite[Claim~6.4]{ott}. Under \(\mathsf P_{\mathrm{fr}}\) a boundary cluster of space--time volume \(V\) is penalized by \(e^{-2\lambda V}\), while closing all bridges to \(\partial\) costs only \(e^{-O(N)}\). We first use this to show that the boundary cluster crosses the annulus \(Q_N\setminus Q_{N/2}\) along boundedly many disjoint paths, and then close the bridges at a vertex cut of bounded size between \(\partial\) and \(Q_{N/2}\times S\), which removes a volume of order \(N\) at polynomial cost.

\begin{proposition}[The boundary cluster]\label{prop:boundary}
There are \(\nu_0,N_0>0\), depending only on \((\beta,J,h,\lambda)\), such that \(\mathsf P_{\mathrm{fr}}(\partial\leftrightarrow Q_{N/4}\times S)\le e^{-\nu_0N}\) for every \(N\ge N_0\) divisible by \(4\).
\end{proposition}

\begin{proof}
\emph{Constants.} Let \(c_0=24J\beta\). Fix \(\delta\in(0,1]\) with \(\beta/\delta\in\N\) and \(q:=12(2h\delta)^{1/2}\le e^{-16(c_0+1)}\), and let \(M_0=\lceil8(c_0+1)/(\lambda\delta)\rceil\).

\emph{Prior.} Let \(R=E_\partial\times S\), so \(\varrho(R)=2J\beta\sum_xk_x=8J\beta(2N+1)\le c_0N\). If \(B\cap R=\emptyset\) then \(\mathcal C_\partial=\{\partial\}\) has measure \(0\), so Lemma~\ref{lem:local}(d) gives \(Z_{\mathrm{fr}}\ge e^{-c_0N}\). Hence \(\mathsf P_{\mathrm{fr}}(A)\le e^{c_0N}\mathsf E[e^{-2\lambda|\mathcal C_\partial|}\one_A]\le e^{c_0N}\mathsf P(A)\) for every event \(A\).

\emph{Blocks.} Divide each circle into \(\beta/\delta\) blocks \([k\delta,(k+1)\delta)\). The blocks form the graph \(L_\delta=\Lambda\times\Z_{\beta/\delta}\), in which a block is adjacent to the blocks with the same time index at neighbouring sites and to the two adjacent blocks at the same site; its degree is at most \(6\). A block is \emph{bad} if it contains a death and \emph{good} otherwise. Let \(G_\delta\) be the event that every self-avoiding path in \(L_\delta\) with \(n\ge N/8\) blocks has at least \(n/2\) good blocks. A path that violates this has at least \(n/2\) bad blocks; there are at most \(|\Lambda|\beta/\delta\) starting blocks, \(6^n\) paths of \(n\) blocks from each, and \(2^n\) choices of the bad blocks, so Lemma~\ref{lem:local}(c) gives
\[
 \mathsf P(G_\delta^c)\le|\Lambda|\frac\beta\delta\sum_{n\ge N/8}12^n(2h\delta)^{n/2}\le|\Lambda|\frac\beta\delta\cdot2q^{N/8}\le e^{-(2c_0+1)N}
\]
for \(N\ge N_0\), and therefore \(\mathsf P_{\mathrm{fr}}(G_\delta^c)\le e^{-(c_0+1)N}\).

\emph{Crossings carry volume.} Let \(a_1,\dots,a_k\) be the arcs of a self-avoiding path in \(G(\omega)\), at sites \(x_1,\dots,x_k\), with \(|\|x_1\|-\|x_k\||\ge N/8\). Following the path inside each arc and across each bridge gives a nearest-neighbour path of blocks in \(L_\delta\). Its loop erasure is self-avoiding and, since the \(\ell^\infty\) norm of the site changes by at most \(1\) per step, has \(n\ge|\|x_1\|-\|x_k\||+1\) blocks. Each of these blocks meets one of the arcs \(a_i\), and a good block that meets an arc lies inside it. So on \(G_\delta\) the arcs satisfy \(\sum_i|a_i|\ge\delta n/2\ge\delta(|\|x_1\|-\|x_k\||+1)/2\). Paths with disjoint sets of arcs contribute disjoint blocks.

\emph{Step 1: few crossings.} Let \(A_1\) be the event that \(G(\omega)\) contains at most \(M_0\) paths from \(\partial\) to arcs at sites of \(Q_{N/2}\) that are pairwise disjoint except at \(\partial\). On \(A_1^c\cap G_\delta\) there are \(M_0+1\) such paths. Each of them starts at an arc at a site of norm \(N\) and ends at a site of norm at most \(N/2\), and all their arcs belong to \(\mathcal C_\partial\), so \(|\mathcal C_\partial|\ge(M_0+1)\delta N/4\). Hence
\[
 \mathsf P_{\mathrm{fr}}(A_1^c\cap G_\delta)\le e^{c_0N}e^{-\lambda(M_0+1)\delta N/2}\le e^{-(3c_0+4)N}.
\]

\emph{Step 2: a cut of bounded size.} No arc at a site of \(Q_{N/2}\) is adjacent to \(\partial\) in \(G(\omega)\). By Menger's theorem in its fan form \cite[Theorem~3.3.1 and Corollary~3.3.4]{diestel}, on \(A_1\) there is a set of at most \(M_0\) arcs that meets every path from \(\partial\) to an arc at a site of \(Q_{N/2}\). Order the arcs by their site, in a fixed enumeration of \(\Lambda\), and then by the time of the death at which they start (\(0\) for a full circle), and let \(V_1(\omega)\) be the lexicographically first such set of minimal size; by the measurability remark above, \(V_1\) is a Borel function of \(\omega\). Let \(R_1(\omega)\) be the set of bridges of \(\omega\) incident to an arc of \(V_1(\omega)\), and \(T_1\omega=\omega\setminus R_1(\omega)\), with the same deaths and hence the same arcs. In \(G(T_1\omega)\) the arcs of \(V_1\) are isolated, so \(\mathcal C_\partial(T_1\omega)\subset\mathcal C_\partial(\omega)\) contains no arc at a site of \(Q_{N/2}\). Let \(E=A_1\cap G_\delta\cap\{\partial\leftrightarrow Q_{N/4}\times S\}\). On \(E\), a path in \(G(\omega)\) from \(\partial\) to an arc at a site of \(Q_{N/4}\) ends with a stretch of arcs at sites of \(Q_{N/2}\), from norm \(N/2\) to norm at most \(N/4\); these arcs lie in \(\mathcal C_\partial(\omega)\setminus\mathcal C_\partial(T_1\omega)\), so \(|\mathcal C_\partial(\omega)|-|\mathcal C_\partial(T_1\omega)|\ge\delta N/8\). Therefore
\[
 \mathsf E\bigl[\one_Ee^{-2\lambda|\mathcal C_\partial(\omega)|}\bigr]\le e^{-\lambda\delta N/4}\,\mathsf E\bigl[\one_Ee^{-2\lambda|\mathcal C_\partial(T_1\omega)|}\bigr].
\]

\emph{Many-to-one.} We bound the right side by Lemma~\ref{lem:local}(a), (b) for bridges. Writing \(\bar\xi=\{\xi_1,\dots,\xi_m\}\), we have
\[
 \one_E(\omega)e^{-2\lambda|\mathcal C_\partial(T_1\omega)|}=\sum_{m\ge0}\frac1{m!}\sum_{(\xi_1,\dots,\xi_m)}\one\{\bar\xi=R_1(\omega)\}\,\one_E(\omega)\,e^{-2\lambda|\mathcal C_\partial(\omega\setminus\bar\xi)|},
\]
the inner sum running over ordered \(m\)-tuples of distinct bridges of \(\omega\). By Lemma~\ref{lem:local}(a), with \(c\le1\) for bridges, the expectation becomes an integral over re-added bridges \(\xi_1,\dots,\xi_m\) with density at most \((2J)^m\). We drop every constraint except that the \(\xi_i\) are incident to \(V_1(\omega\cup\{\xi_1,\dots,\xi_m\})\), which is a set of at most \(M_0\) arcs of \(\omega\), because bridges do not change the arcs. For a set \(V\) of at most \(M_0\) arcs, the bridges incident to \(V\) range over a set of Lebesgue measure at most \(4M_0\beta\), since every site of \(\Lambda\) has exactly four incident edges in \(E_\Lambda\cup E_\partial\). Summing over the at most \((1+\#\text{arcs})^{M_0}\) such sets \(V\),
\[
 \mathsf E\bigl[\one_Ee^{-2\lambda|\mathcal C_\partial(T_1\omega)|}\bigr]\le\sum_{m\ge0}\frac{(8JM_0\beta)^m}{m!}\,\mathsf E\bigl[e^{-2\lambda|\mathcal C_\partial|}(1+\#\text{arcs})^{M_0}\bigr]=e^{8JM_0\beta}\,\mathsf E\bigl[e^{-2\lambda|\mathcal C_\partial|}(1+\#\text{arcs})^{M_0}\bigr].
\]
The number of arcs is at most \(|\Lambda|+D(K)\). Let \(T=4h\beta|\Lambda|\). By Lemma~\ref{lem:local}(c), \(\mathsf E[2^{D(K)}]\le e^{2h\beta|\Lambda|}\), so \(\mathsf P(D(K)\ge T)\le e^{-(4\log2-2)h\beta|\Lambda|}\), and the moments \(\mathsf E[D(K)^j]\) are bounded by polynomials in \(|\Lambda|\) (expand \(D^j\) in falling factorials). By the Cauchy--Schwarz inequality,
\[
 \mathsf E\bigl[e^{-2\lambda|\mathcal C_\partial|}(1+\#\text{arcs})^{M_0}\bigr]\le\bigl(1+(1+4h\beta)|\Lambda|\bigr)^{M_0}Z_{\mathrm{fr}}+P_1(N)\,e^{-(2\log2-1)h\beta|\Lambda|},
\]
with \(P_1\) a polynomial. Dividing by \(Z_{\mathrm{fr}}\ge e^{-c_0N}\) and using \(|\Lambda|=(2N+1)^2\),
\[
 \mathsf P_{\mathrm{fr}}(E)\le e^{-\lambda\delta N/4+8JM_0\beta}\Bigl[\bigl(1+(1+4h\beta)(2N+1)^2\bigr)^{M_0}+P_1(N)e^{c_0N-(2\log2-1)h\beta(2N+1)^2}\Bigr]\le e^{-\lambda\delta N/8}
\]
for \(N\ge N_0\), since \(M_0\) does not depend on \(N\).

\emph{Conclusion.} \(\mathsf P_{\mathrm{fr}}(\partial\leftrightarrow Q_{N/4}\times S)\le\mathsf P_{\mathrm{fr}}(G_\delta^c)+\mathsf P_{\mathrm{fr}}(A_1^c\cap G_\delta)+\mathsf P_{\mathrm{fr}}(E)\le e^{-\nu_0N}\) with \(\nu_0=\min(1,\lambda\delta/8)/2\), for \(N\ge N_0\).
\end{proof}

The constants are poor: \(M_0\) is of order \((1+J\beta)/(\lambda\delta)\), with \(\delta\) exponentially small in \(J\beta\), and \(N_0\) is correspondingly large. Only their independence of \(N\) matters.

\subsection{Proof of Theorem~\ref{thm:decay}}

Let \(N\ge N_0\) be divisible by \(4\). By Lemmas~\ref{lem:plusfree} (at \(N\) and at \(N/4\)) and~\ref{lem:freeminus}, \(\mathsf P^-\le2\mathsf P_{\mathrm{fr}}\) and Proposition~\ref{prop:boundary},
\[
 \mu^+_{Q_N}(\sigma_o)-\mu^-_{Q_N}(\sigma_o)\le4(2N+1)J\beta c_2\bigl(e^{-c_1N}+e^{-c_1N/4}\bigr)+4e^{-\nu_0N}\le C'e^{-\nu'N}
\]
with \(\nu'=\min(c_1/4,\nu_0)/2\) and a constant \(C'\). For other \(N\ge4\), let \(N'=4\lfloor N/4\rfloor\). By the DLR property and Lemma~\ref{lem:mw}(c), \(\mu^+_{Q_N}(\sigma_o)\le\mu^+_{Q_{N'}}(\sigma_o)\) and \(\mu^-_{Q_N}(\sigma_o)\ge\mu^-_{Q_{N'}}(\sigma_o)\), so the bound at \(N'\) applies with an extra factor \(e^{3\nu'}\). The finitely many remaining \(N\) are covered by the trivial bound \(2\) after enlarging the constant. This proves Theorem~\ref{thm:decay}, uniformly in \(s_0\).
\qed

\paragraph{A remark on the proof of \cite[Claim~6.4]{ott}.} Proposition~\ref{prop:boundary} does not use Ott's Claim~6.4. The counting in the proof of that claim needs an adjustment: in the many-to-one estimate for \(1<i\le d\) \cite[pp.~693--694]{ott}, the map \(T_{i-1}\) can close up to \(N^{d-i+1}\) edges, while the entropy factor accounts for \(N^{d-i}\) of them, and with \(N^{d-i+1}\) closed edges the estimate as printed does not close. The argument can be completed with a different crossing schedule. The proof of Proposition~\ref{prop:boundary} uses one, reducing first to boundedly many disjoint crossings and then cutting at a set of bounded size, and proves Proposition~\ref{prop:boundary} in full. For general \(d\) we have sketched a schedule of the same kind but not proved it; we do not need it.

\section{Remarks}\label{sec:remarks}

\emph{Shapes.} The argument uses squares at two places: the surgery of Proposition~\ref{prop:mos}, whose geometry is that of \cite[Section~2]{mos}, and the localization in Proposition~\ref{prop:stretched}. Tori are covered because their large subsquares are squares of \(\Z^2\). Other shapes with a good covering by squares may be treatable in the same way; we have not pursued this.

\emph{The remaining parameters.} Theorems~\ref{thm:main} and~\ref{thm:field} leave out only the zero-field set \(\lambda=0\), \(J/h\ge\rho_c(\beta h)\). There the decay property~\eqref{eq:bd} fails for \(J/h>\rho_c(\beta h)\), and the dynamical arguments of Section~\ref{sec:dynamics} do not apply.

\emph{Other chains.} The result concerns the single-worldline heat-bath chain in continuous imaginary time. Cluster algorithms on the space--time random-cluster representation, such as a space--time Swendsen--Wang chain, are not covered. Routes through a logarithmic Sobolev inequality are not available, because the logarithmic Sobolev constant of the worldline dynamics is infinite \cite[p.~2]{mw}.

\appendix
\section{Crawford and Ioffe's bound on boxes}\label{app:ci}

In this appendix \(G=(V,E)\) is a finite graph, \(J_e\ge0\) for \(e\in E\), \(g\colon V\to\R\), \(h>0\), and
\[
 H=-\sum_{xy\in E}J_{xy}Z_xZ_y-\sum_{x\in V}g_xZ_x-h\sum_{x\in V}X_x
\]
acts on \((\mathbb C^2)^{\otimes V}\). Let \(\nu_g\) be the measure on \(\Sigma^V\) with density proportional to \(\exp\bigl(\sum_{xy}J_{xy}\sigma_x\bullet\sigma_y+\sum_xg_x\sigma_x\bullet\one\bigr)\) with respect to \(\varphi^{\otimes V}\). For points \(u_i=(x_i,t_i)\), \(i=1,\dots,a\), with \(0\le t_1\le\dots\le t_a<\beta\), define the time-ordered trace
\[
 T(u_1,\dots,u_a)=\operatorname{tr}\bigl(e^{-(\beta-t_a)H}Z_{x_a}e^{-(t_a-t_{a-1})H}\cdots Z_{x_1}e^{-t_1H}\bigr).
\]

\subsection{A Feynman--Kac formula at unequal times}

\begin{lemma}\label{lem:fk}
\(T(u_1,\dots,u_a)/\operatorname{tr}e^{-\beta H}=\nu_g(\sigma_{u_1}\cdots\sigma_{u_a})\).
\end{lemma}

\begin{proof}
In the eigenbasis of the \(Z_x\), indexed by \(\sigma\in\{-1,1\}^V\), write \(-H=U+B\) with \(U(\sigma)=\sum_{xy}J_{xy}\sigma_x\sigma_y+\sum_xg_x\sigma_x\) diagonal and \(B=h\sum_xX_x\), where \(X_x\) flips the coordinate \(x\). The Dyson expansion
\[
 e^{s(U+B)}=\sum_{n\ge0}\int_{0<r_1<\dots<r_n<s}e^{(s-r_n)U}Be^{(r_n-r_{n-1})U}B\cdots Be^{r_1U}\dd r_1\cdots\dd r_n
\]
converges absolutely, and its \((\sigma,\sigma')\) entry is \(e^{sh|V|}\E_\sigma\bigl[e^{\int_0^sU(\Xi_r)\dd r}\one\{\Xi_s=\sigma'\}\bigr]\), where \((\Xi_r)\) is the process in which each coordinate flips at the points of an independent Poisson process of intensity \(h\): the term of order \(n\) is the contribution of the paths with \(n\) flips, at times \(r_1<\dots<r_n\). All matrices involved are real symmetric, so \(T(u_1,\dots,u_a)\) is also the trace of the product in the reverse order, \(e^{-t_1H}Z_{x_1}e^{-(t_2-t_1)H}\cdots Z_{x_a}e^{-(\beta-t_a)H}\). Expanding each exponential as above and using the Markov property at \(t_1,\dots,t_a\),
\[
 T(u_1,\dots,u_a)=e^{\beta h|V|}\sum_\sigma\E_\sigma\Bigl[e^{\int_0^\beta U(\Xi_r)\dd r}\prod_{i=1}^a\Xi_{t_i}(x_i)\,\one\{\Xi_\beta=\sigma\}\Bigr].
\]
The measure \(\sum_\sigma\PP_\sigma(\Xi\in\cdot,\Xi_\beta=\sigma)\) is a product over sites of the law of a path with a uniform initial sign and Poisson flips of intensity \(h\), restricted to an even number of flips, which is a constant multiple of \(\varphi^{\otimes V}\); and \(e^{\int_0^\beta U(\Xi_r)\dd r}\) is the density of \(\nu_g\) up to a constant. Dividing by the case \(a=0\) proves the lemma.
\end{proof}

For \(t_1\le t_2\), \(T(u_1,u_2)\) equals the trace \(\operatorname{tr}(\hat\sigma^z_{u_1}\hat\sigma^z_{u_2}e^{-\beta H})=\operatorname{tr}(Z_{x_1}e^{-(t_2-t_1)H}Z_{x_2}e^{-(\beta-t_2+t_1)H})\) in which Crawford and Ioffe define imaginary-time correlations, with \(\hat\sigma^z_{(x,t)}=e^{-tH}Z_xe^{tH}\) \cite[Section~2]{ci} (use cyclicity and transposition), and \(T(u_1)=\operatorname{tr}(Z_{x_1}e^{-\beta H})\). So their truncated two-point function is the covariance \(\Cov_{\nu_g}(\sigma_{u_1},\sigma_{u_2})\); for \(t_1>t_2\) exchange the points, since their representation of the two-point function is symmetric in the two points \cite[(2.3)]{ci}. The equal-time case is \cite[Proposition~2.2]{mw} and \cite[(2.11)]{bg}.

\subsection{The representation in the transverse basis}

Let \(|r\rangle=(|{+}\rangle+|{-}\rangle)/\sqrt2\) and \(|l\rangle=(|{+}\rangle-|{-}\rangle)/\sqrt2\), and use the basis \(|\kappa\rangle\), \(\kappa\in\{r,l\}^V\), of eigenvectors of the \(X_x\). In this basis \(Z_x\) flips the label at \(x\), \(Z_xZ_y\) flips the labels at \(x\) and \(y\), and \(\Sigma^x_x=(I+X_x)/2\) is the projection onto \(\{\kappa_x=r\}\). Assume \(g\ge0\). Then
\[
 -H+h|V|=\sum_{xy\in E}J_{xy}Z_xZ_y+\sum_xg_xZ_x+2h\sum_x\Sigma^x_x=\sum_kq_kU_k,
\]
with rates \(q_k\ge0\) and matrices \(U_k\) that are permutation matrices or diagonal \(0/1\) matrices. Following Crawford and Ioffe, call the Poisson processes of intensity \(J_{xy}\) on the edges and \(g_x\) at the sites \emph{flips} and those of intensity \(2h\) at the sites \emph{marks}, and say that a function \(\kappa\colon V\times S\to\{r,l\}\), piecewise constant and \(\beta\)-periodic in time, is \emph{compatible} with a realization \((\xi,m)\) and a finite set \(A\subset V\times S\) if it jumps exactly at the points of \(A\), at the flips at its site and at the flips of the edges at its site, and equals \(r\) at the marks at its site \cite[Section~2]{ci}.

\begin{lemma}\label{lem:rep}
Let \(q=\sum_kq_k\), \(A=\{u_1,\dots,u_a\}\) and \(t_1\le\dots\le t_a\). Then
\[
 T(u_1,\dots,u_a)=e^{\beta(q-h|V|)}\,\E\bigl[\#\{\kappa\text{ compatible with }(\xi,m)\text{ and }A\}\bigr].
\]
This is the representation \cite[(2.1)--(2.3)]{ci}, which Crawford and Ioffe take from Ioffe's lectures \cite{ioffe}, with their intensities \((\rho J_{i-j},h,\lambda)\) replaced by \((J_{xy},g_x,2h)\), on an arbitrary finite graph and with edge- and site-dependent intensities.
\end{lemma}

\begin{proof}
For \(s\ge0\), \(e^{s\sum_kq_k(U_k-I)}=\E[U_{k_n}\cdots U_{k_1}]\), where \((r_j,k_j)_{j\le n}\) are the points, in increasing order of time, of independent Poisson processes of intensities \(q_k\) on \([0,s)\): given \(n\), the types are independent with law \(q_k/q\), so the conditional expectation is \((q^{-1}\sum_kq_kU_k)^n\), and summing over the Poisson\((sq)\) law of \(n\) gives \(e^{-sq}e^{s\sum_kq_kU_k}\). Since \(-H=\sum_kq_k(U_k-I)+(q-h|V|)I\), splitting \([0,\beta)\) at \(t_1,\dots,t_a\) and using the independence of Poisson processes on disjoint intervals gives \(T(u_1,\dots,u_a)=e^{\beta(q-h|V|)}\E\operatorname{tr}\Pi\), where \(\Pi\) is the time-ordered product of the \(U_{k_j}\) and the inserted \(Z_{x_i}\). Each factor maps every basis vector to a basis vector or to \(0\), so \(\operatorname{tr}\Pi\) is the number of initial labels whose trajectory under the successive factors is never sent to \(0\) and returns to itself at time \(\beta\). These trajectories are exactly the compatible functions \(\kappa\).
\end{proof}

The constant \(e^{\beta(q-h|V|)}\) cancels in all ratios; Crawford and Ioffe normalize the partition function differently by a constant factor, which is irrelevant.

\subsection{Proof of Proposition~\ref{prop:ci}}

Apply the above to \(G=(Q_N,E_\Lambda)\) with \(J_e=J\) and \(g\ge\lambda>0\). By Lemmas~\ref{lem:fk} and~\ref{lem:rep}, \(\Cov_{\nu_g}(\sigma_u,\sigma_v)\) is given by the formulas \cite[(2.1)--(2.3)]{ci} for this graph and these intensities. Crawford and Ioffe derive their Lemma~5.1, the bound \(\langle\hat\sigma^z_u;\hat\sigma^z_v\rangle\le c_2e^{-c_1d(u,v)}\) with \(d(u,v)=|j-i|+|t-s|\) uniformly in the volume, \(\beta\), \(u\) and \(v\), from these formulas in the following steps \cite[Sections~2, 3 and~5]{ci}. We list what each step uses and what changes on \(Q_N\) with the field \(g\).
\begin{enumerate}
\item \emph{Replicas} \cite[(2.6)]{ci}: two independent copies of the flips and marks, whose union has doubled intensities and given which each point belongs to either copy with probability \(1/2\). This holds for any intensities.
\item \emph{Switching lemma} \cite[(3.1)--(3.4) and Theorem~3.1, (3.5)]{ci}: for each fixed realization of the combined flips and marks, a measure-preserving injection between sets of pairs of compatible labels. It uses neither the intensities nor the geometry. It gives \(\Cov_{\nu_g}(\sigma_u,\sigma_v)\) as a nonnegative expression, which is the lower bound in Proposition~\ref{prop:ci}.
\item \emph{FKG for the marks} \cite[(5.2)--(5.3)]{ci}: the marks of the two copies are Poisson processes of intensity \(2h\) each; the longitudinal field is not involved.
\item \emph{First passage} \cite[(5.4)]{ci}. For \(\delta\le1\) with \(\beta/\delta\in\N\), a block \(\{x\}\times[(k-1)\delta,k\delta)\) is bad if the combined marks, of intensity \(4h\), hit it; blocks are bad independently with probability at most \(4h\delta\). Let \(T_\delta(p,p')\) be the minimal number of good blocks, times \(\delta\), on a block path from \(p\) to \(p'\) in \(Q_N\times\Z_{\beta/\delta}\), and \(d_\delta(p,p')\) the minimal number of blocks on such a path. If \(T_\delta(p,p')<\delta d_\delta(p,p')/2\), some self-avoiding block path from \(p\) to \(p'\) with \(n\ge d_\delta(p,p')\) blocks has at least \(n/2\) bad blocks, so
\[
 \PP\bigl(T_\delta(p,p')<\delta d_\delta(p,p')/2\bigr)\le\sum_{n\ge d_\delta(p,p')}6^n2^n(4h\delta)^{n/2}\le2\cdot2^{-d_\delta(p,p')}
\]
for \(\delta\le\delta_0(h)\). This is \cite[(5.4)]{ci} on the box. Every nearest-neighbour path from \(x\) to \(y\) has at least \(\|x-y\|_1\) steps, so \(d_\delta(p_u,p_v)\ge\|x-y\|_1+|t-t'|_S/\delta\ge d(u,v)\) for the blocks \(p_u,p_v\) containing \(u,v\), so \cite[(5.7)]{ci} holds with \(c_3=1\).
\item \emph{Reduction} \cite[(5.5)--(5.8)]{ci}: unchanged. This includes the step in which Crawford and Ioffe condition on the set of points connected to both \(u\) and \(v\) \cite[proof of Lemma~5.1]{ci}, which we use as published.
\item \emph{Embedding} \cite[(5.9)--(5.11)]{ci}, the only step where the longitudinal field enters. On an interval \(R_l\) at the site \(i_l\), the ghost flips now have intensity \(g(i_l)\). The left side of \cite[(5.9)]{ci} carries the factor \(e^{-2\sum_lg(i_l)|R_l|}\) in place of \cite[(5.10)]{ci}, and the probability of the event \(E(A)\) of an even number of ghost flips in each good block and none elsewhere in \(A\) becomes
\[
 e^{-2\sum_lg(i_l)|R_l|}\prod_l\prod_{p\in G_\delta(R_l)}\cosh(\delta g(i_p))^2\ge e^{-2\sum_lg(i_l)|R_l|}\cosh(\delta\lambda)^{c_3d(u,v)},
\]
since \(\cosh\) is increasing on \([0,\infty)\) and \(g\ge\lambda\). The embedding itself does not depend on the intensities.
\end{enumerate}
The resulting constants depend on \(\delta\), hence on \(h\) and, because \(\delta\) must divide \(\beta\), on \(\beta\) when \(\beta<\delta_0(h)\); and on \(\lambda\). They do not depend on \(N\), \(u\), \(v\), or on any upper bound for \(g\). (Crawford and Ioffe state uniformity in \(\beta\); we do not need it, since Theorem~\ref{thm:decay} allows its constants to depend on \(\beta\).) This proves Proposition~\ref{prop:ci}.
\qed

\section{Proofs for the random-cluster representation}\label{app:rc}

We use the notation of Section~\ref{sec:field}. Two facts about Poisson processes are used. The first is the multivariate Mecke equation \cite[Theorem~4.4]{lp}: if \(\eta\) is a Poisson process on \(X\) with intensity measure \(\varrho\), then for every \(m\ge1\) and every measurable \(F\ge0\),
\[
 \E\Bigl[\sum_{(\xi_1,\dots,\xi_m)}F(\xi_1,\dots,\xi_m,\eta)\Bigr]=\int\E\bigl[F(\xi_1,\dots,\xi_m,\eta\cup\{\xi_1,\dots,\xi_m\})\bigr]\varrho^m(\dd\xi),
\]
where the sum runs over ordered \(m\)-tuples of distinct points of \(\eta\) (our \(\varrho\) is finite and diffuse, so \(\eta\) is simple). The second is the restriction theorem \cite[Theorem~5.2]{lp}: for disjoint measurable \(C_1,C_2\subset X\), the restrictions of \(\eta\) to \(C_1\) and \(C_2\) are independent Poisson processes with intensities \(\varrho\) restricted to \(C_1\) and \(C_2\).

\subsection{Proof of Lemma~\ref{lem:es}}

Consider the joint law of \(\omega\) and the signs. Its density with respect to \(\Pi\) and counting measure is proportional to \(\prod_{\mathcal C}e^{\lambda s_{\mathcal C}|\mathcal C|}\). In terms of the spin field \(\sigma\) on \(K\cup\{\partial\}\) defined by the signs, this is \(\exp(\lambda\sum_x\sigma_x\bullet\one)\) times the indicator that \(\sigma\) is constant on every cluster, that is: each \(\sigma_x\) is constant on the arcs at \(x\), so its flip set \(F_x\) is contained in \(D_x\); \(\sigma_x(t)=\sigma_y(t)\) at every bridge \((xy,t)\); and \(\sigma_x(t)=\sigma_\partial\) at every bridge \((x\partial,t)\). Fix \(\sigma\) and integrate over \(\omega\). The probability that the bridges of intensity \(2J\) on an edge \(xy\) avoid \(\{t:\sigma_x(t)\ne\sigma_y(t)\}\) is \(e^{-2J|\{\sigma_x\ne\sigma_y\}|}=e^{-J\beta}e^{J\sigma_x\bullet\sigma_y}\), and similarly \(e^{-J\beta}e^{J\sigma_\partial\,\sigma_x\bullet\one}\) for each of the \(k_x\) edges between \(x\) and \(\partial\). The deaths at \(x\) form a Poisson process of intensity \(h\), and the constraint is \(D_x\supset F_x\); integrating out the deaths at which \(\sigma_x\) does not flip leaves, for each initial sign, the density \(h^{|F_x|}\) with respect to the flip times, which is a constant multiple of \(\varphi\), as in Section~\ref{sec:spatial}. Hence the law of \((\sigma_\partial,(\sigma_x)_{x\in\Lambda})\) has density proportional to
\[
 \exp\Bigl(J\sum_{xy\in E_\Lambda}\sigma_x\bullet\sigma_y+J\sum_xk_x\sigma_\partial\,\sigma_x\bullet\one+\lambda\sum_x\sigma_x\bullet\one\Bigr)
\]
with respect to \(\varphi^{\otimes\Lambda}\) times counting measure on \(\sigma_\partial\), and given \(\sigma_\partial=-1\) this is \(\mu^-_\Lambda\). Summing over the signs for fixed \(\omega\) gives \(f(\omega)\), so \(\omega\) has law \(\mathsf P\), and given \(\omega\) the signs are independent with the stated probabilities. In particular \(\PP(\sigma_\partial=-1\mid\omega)=e^{-\lambda|\mathcal C_\partial|}/(2\cosh\lambda|\mathcal C_\partial|)=p(\omega)\). Given \(\omega\) and \(\sigma_\partial=-1\), \(\sigma_u=-1\) if \(u\in\mathcal C_\partial\), and otherwise \(\sigma_u\) has conditional mean \(\tanh(\lambda|\mathcal C_u|)\); multiplying by \(p(\omega)\) and integrating gives \eqref{eq:minus-rep}, since \(\PP(\sigma_\partial=-1)=\mathsf E[p]\). Part (ii) is the same computation on \(W\) without \(\partial\); on an arc of a fibre, the deaths at which the path does not flip integrate out to a uniform initial sign and flips of intensity \(h\), up to a constant.
\qed

\subsection{Proof of Lemma~\ref{lem:local}}

(a) Apply the Mecke equation under \(\Pi\) to \(F(\xi_1,\dots,\xi_m,\eta\setminus\{\xi_1,\dots,\xi_m\})f(\eta)\), divide by \(\Pi(f)\), and write \(f(\omega\cup\{\xi_1,\dots,\xi_m\})/f(\omega)\) as the telescoping product of the \(c(\xi_i;\omega\cup\{\xi_1,\dots,\xi_{i-1}\})\); \(f>0\) everywhere.

(b) Adding a bridge either joins two clusters of measures \(a,b\), which multiplies \(f\) by \(2\cosh(\lambda(a+b))/(4\cosh(\lambda a)\cosh(\lambda b))\in[1/2,1]\) because \(\cosh x\cosh y\le\cosh(x+y)\le2\cosh x\cosh y\) for \(x,y\ge0\), or leaves the clusters unchanged. Adding a death either leaves the partition into clusters and their measures unchanged (this includes the first death on a circle) or splits a cluster in two, which multiplies \(f\) by a factor in \([1,2]\) by the same inequality.

(c) For disjoint \(b_i\), \(\mathsf P(D(b_i)\ge1\ \forall i)\le\mathsf E[\prod_iD(b_i)]\), and \(\prod_iD(b_i)\) is the sum over ordered \(m\)-tuples of distinct deaths with \(\xi_i\in b_i\). By (a) and (b) its expectation is at most \(\prod_i2h|b_i|\). The factorial moment is the case \(b_i=K\) without the disjointness, by the same computation.

(d) Under \(\Pi\), \(\omega\cap R\) and \(\omega\setminus R\) are independent by the restriction theorem, and \(f(\omega)\le f(\omega\setminus R)\) by (b). Hence \(\Pi(f)\le\Pi(f(\omega\setminus R))=\Pi(f\one\{\omega\cap R=\emptyset\})/\Pi(\omega\cap R=\emptyset)=e^{\varrho(R)}\,\Pi(f\one\{\omega\cap R=\emptyset\})\), which is the claim.
\qed

\subsection{Proof of Proposition~\ref{prop:markov}}

For a configuration \(\eta\) let \(F(\eta)\subset X\) be the union of \(\bar{\mathcal C}_\partial(\eta)\subset X_D\), of \(E_\partial\times S\), and of the bridges \((xy,t)\in E_\Lambda\times S\) with \((x,t)\in\mathcal C_\partial(\eta)\) or \((y,t)\in\mathcal C_\partial(\eta)\). Up to a \(\varrho\)-null set, \(X\setminus F(\eta)=W(\eta)\sqcup X_B(W(\eta))\).

\begin{lemma}\label{lem:in}
For every configuration \(\omega\):
\begin{enumerate}
\item[(a)] \(\mathcal C_\partial(\omega_{\mathrm{in}})=\mathcal C_\partial(\omega)\), and \((\omega_{\mathrm{in}})_{\mathrm{in}}=\omega_{\mathrm{in}}\);
\item[(b)] if \(\eta=\eta_{\mathrm{in}}\) and \(\zeta\) is disjoint from \(\eta\), then \((\eta\cup\zeta)_{\mathrm{in}}=\eta\) if and only if \(\zeta\cap F(\eta)=\emptyset\);
\item[(c)] in that case the clusters of \(\eta\cup\zeta\) other than \(\mathcal C_\partial\) are the clusters of \(\zeta\), regarded as a configuration of the domain \(W(\eta)\), with the same measures.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(\mathcal C=\mathcal C_\partial(\omega)\) and \(\eta=\omega_{\mathrm{in}}\). Each arc of \(\mathcal C\) is an arc of \(\eta\): a full circle has no deaths of \(\omega\), hence none of \(\eta\); otherwise its endpoints are deaths of \(\omega\) in \(\bar{\mathcal C}\), hence of \(\eta\), and no death of \(\omega\) lies inside it. Every bridge of \(\omega\) incident to \(\mathcal C\cup\{\partial\}\) belongs to \(\eta\) and, because \(\mathcal C\) is a cluster, has both endpoints in \(\mathcal C\cup\{\partial\}\); and \(\eta\) has no other bridges. So the cluster of \(\partial\) in \(G(\eta)\) consists of the arcs of \(\mathcal C\). Then all deaths of \(\eta\) lie in \(\bar{\mathcal C}\) and all its bridges are incident to \(\mathcal C\cup\{\partial\}\), so \(\eta_{\mathrm{in}}=\eta\).

(b) Let \(\mathcal C=\mathcal C_\partial(\eta)\). If \(\zeta\cap F(\eta)=\emptyset\), then \(\zeta\) has no death in \(\bar{\mathcal C}\) and no bridge incident to \(\mathcal C\cup\{\partial\}\), so the arcs of \(\mathcal C\) are arcs of \(\eta\cup\zeta\) and the bridges of \(\eta\cup\zeta\) incident to them are those of \(\eta\); hence \(\mathcal C_\partial(\eta\cup\zeta)=\mathcal C\) and \((\eta\cup\zeta)_{\mathrm{in}}=\eta\). Conversely, if \((\eta\cup\zeta)_{\mathrm{in}}=\eta\), then by (a) \(\mathcal C_\partial(\eta\cup\zeta)=\mathcal C_\partial(\eta)=\mathcal C\), and all deaths of \(\eta\cup\zeta\) in \(\bar{\mathcal C}\) and all its bridges incident to \(\mathcal C\cup\{\partial\}\) belong to \(\eta\), so \(\zeta\cap F(\eta)=\emptyset\).

(c) At each site, the arcs of \(\eta\cup\zeta\) outside \(\mathcal C\) are the components of \(W(\eta)_x\setminus D_x(\zeta)\), because the endpoints of the arcs of \(\mathcal C\) are deaths of \(\eta\); and the remaining bridges are those of \(\zeta\), which avoid \(\mathcal C\cup\{\partial\}\) and therefore join points of \(W(\eta)\) (time coordinates being distinct).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:markov}]
The first two statements are Lemma~\ref{lem:in}(a) and Lemma~\ref{lem:in}(c) with \(\eta=\omega_{\mathrm{in}}\), \(\zeta=\omega_{\mathrm{out}}\). For the disintegration, write \(\bar\xi=\{\xi_1,\dots,\xi_m\}\) and note that \(\omega_{\mathrm{in}}\) is the only subset of \(\omega\) that equals \(\omega_{\mathrm{in}}\). Hence, by the Mecke equation applied for each \(m\) to the function
\[
 (\xi_1,\dots,\xi_m,\mu)\mapsto\one\{\mu_{\mathrm{in}}=\bar\xi\}\,f(\mu)\,H(\bar\xi,\mu\setminus\bar\xi),
\]
the ordered tuples contributing a factor \(1/m!\),
\[
 \Pi\bigl(fH(\omega_{\mathrm{in}},\omega_{\mathrm{out}})\bigr)=\sum_{m\ge0}\frac1{m!}\int\varrho^m(\dd\xi)\,\E_\Pi\bigl[\one\{(\bar\xi\cup\omega)_{\mathrm{in}}=\bar\xi\}f(\bar\xi\cup\omega)H(\bar\xi,\omega)\bigr].
\]
By Lemma~\ref{lem:in}(a)--(b), \(\one\{(\bar\xi\cup\omega)_{\mathrm{in}}=\bar\xi\}=\one\{\bar\xi_{\mathrm{in}}=\bar\xi\}\one\{\omega\cap F(\bar\xi)=\emptyset\}\) almost surely, and on this event \(f(\bar\xi\cup\omega)=2\cosh(\lambda|\mathcal C_\partial(\bar\xi)|)f_{W(\bar\xi)}(\omega)\) by Lemma~\ref{lem:in}(c). By the restriction theorem, \(\Pi(\omega\cap F(\bar\xi)=\emptyset)=e^{-\varrho(F(\bar\xi))}\), and on this event \(\omega\) has law \(\Pi_{W(\bar\xi)}\). Therefore the expectation inside the integral equals
\[
 \one\{\bar\xi_{\mathrm{in}}=\bar\xi\}\,e^{-\varrho(F(\bar\xi))}\,2\cosh(\lambda|\mathcal C_\partial(\bar\xi)|)\,\Pi_{W(\bar\xi)}(f_{W(\bar\xi)})\,\bar H(\bar\xi).
\]
The same computation with \(H\) replaced by \(\bar H(\omega_{\mathrm{in}})\) gives the same expression, because \(\bar H(\eta)\) depends only on \(\eta\). Dividing by \(\Pi(f)\) proves \(\mathsf E[H(\omega_{\mathrm{in}},\omega_{\mathrm{out}})]=\mathsf E[\bar H(\omega_{\mathrm{in}})]\). The integrands are measurable by the measurability remark of Section~\ref{sec:field}, and \(\bar H(\eta)\) is the ratio of \(\E_\Pi[\one\{\omega\cap F(\eta)=\emptyset\}f_{W(\eta)}(\omega)H(\eta,\omega)]\) and the same expression with \(H=1\), which is measurable in \(\eta\) by Fubini's theorem.
\end{proof}

The proof shows that the law of \(\omega_{\mathrm{in}}\) under \(\mathsf P\) has density
\[
 \Pi(f)^{-1}\one\{\eta_{\mathrm{in}}=\eta\}\,2\cosh(\lambda|\mathcal C_\partial(\eta)|)\,e^{-\varrho(F(\eta))}\,\Pi_{W(\eta)}(f_{W(\eta)})
\]
with respect to \(\varrho^m/m!\) on configurations of \(m\) points, for each \(m\ge0\).

\end{document}